\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{gp22g}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{gp22g}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}

\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{gp22g}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{gp22g}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{gp22g}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{gp22g}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\newif\if@gp@fixedwide
\newcommand{\bodypassage}{\par\newpage\global\@gp@fixedwidetrue}
\newcommand{\notepassage}[1]{\par\newpage\global\@gp@fixedwidefalse}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \if@gp@fixedwide\@gp@wantwidetrue\fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@CM03\endcsname{%
  Attilio Cucchieri and Tereza Mendes.
  \href{https://arxiv.org/abs/hep-lat/0301019}{\emph{Critical slowing-down in $\mathrm{SU}(2)$ Landau-gauge-fixing algorithms at $\beta=\infty$}}.
  Comput. Phys. Commun. \textbf{154} (2003), 1--48. arXiv:hep-lat/0301019.}
\expandafter\def\csname paper@CM12\endcsname{%
  Attilio Cucchieri and Tereza Mendes.
  \href{https://arxiv.org/abs/1204.0216}{\emph{Minimal Landau background gauge on the lattice}}.
  Phys. Rev.~D \textbf{86} (2012), 071503. arXiv:1204.0216.}
\expandafter\def\csname paper@Fa02\endcsname{%
  Michael Farber.
  \href{https://arxiv.org/abs/math/0006085}{\emph{Topology of billiard problems, II}}.
  Duke Math.~J. \textbf{115} (2002), 587--621. arXiv:math/0006085.}
\expandafter\def\csname paper@CDHP25\endcsname{%
  Colin Crowley, Galen Dorpalen-Barry, Andr\'e Henriques and Nicholas Proudfoot.
  \href{https://arxiv.org/abs/2502.12768}{\emph{The geometry of zonotopal algebras I: cohomology of graphical configuration spaces}}.
  arXiv:2502.12768 (2025).}
\expandafter\def\csname paper@St25\endcsname{%
  Maximilian Stegemeyer.
  \href{https://arxiv.org/abs/2503.21348}{\emph{Extensions of the loop product and coproduct, the space of antipodal paths and resonances of closed geodesics}}.
  arXiv:2503.21348 (2025).}
\expandafter\def\csname paper@Sh94\endcsname{%
  Yu.~A.~Shashkin.
  \href{https://doi.org/10.5486/PMD.1994.1438}{\emph{Local degrees of simplicial mappings}}.
  Publ. Math. Debrecen \textbf{45} (1994), 407--413.}
\expandafter\def\csname paper@JT07\endcsname{%
  J\"urgen Jost and Leonard Todjihounde.
  \href{https://doi.org/10.2140/pjm.2007.231.437}{\emph{Harmonic nets in metric spaces}}.
  Pacific J.~Math. \textbf{231} (2007), 437--444.}
\expandafter\def\csname paper@Vi88\endcsname{%
  Claude Viterbo.
  \href{http://www.numdam.org/item?id=AIHPC_1988__5_3_221_0}{\emph{Indice de Morse des points critiques obtenus par minimax}}.
  Ann. Inst. H.~Poincar\'e Anal. Non Lin\'eaire \textbf{5} (1988), 221--225.}
\expandafter\def\csname paper@BJJ83\endcsname{%
  Jean-Claude Bermond, Bill Jackson and Fran\c{c}ois Jaeger.
  \href{https://doi.org/10.1016/0095-8956(83)90056-4}{\emph{Shortest coverings of graphs with cycles}}.
  J.~Combin. Theory Ser.~B \textbf{35} (1983), 297--308.}
\expandafter\def\csname paper@GKMRR25\endcsname{%
  Luk\'a\v{s} G\'aborik, Sascha Kurz, Giuseppe Mazzuoccolo, Jozef Rajn\'ik and Florian Rieg.
  \href{https://arxiv.org/abs/2510.22234}{\emph{Manhattan and Chebyshev flows}}.
  arXiv:2510.22234 (2025).}
\expandafter\def\csname paper@HMM26\endcsname{%
  Hussein Houdrouge, Bobby Miraftab and Pat Morin.
  \href{https://arxiv.org/abs/2602.21526}{\emph{2-dimensional unit vector flows}}.
  arXiv:2602.21526 (2026).}
\expandafter\def\csname paper@Ja07\endcsname{%
  Kamal Jain.
  \href{https://www.openproblemgarden.org/op/unit_vector_flows}{\emph{Unit vector flows}}.
  Open Problem Garden (2007).}
\expandafter\def\csname paper@LLLS26a\endcsname{%
  Chenxing Li, Jiaao Li, Rong Luo and Bo Su.
  \href{https://arxiv.org/abs/2601.12036}{\emph{High-dimensional $p$-normed flows}}.
  arXiv:2601.12036 (2026).}
\expandafter\def\csname paper@LLLS26b\endcsname{%
  Chenxing Li, Jiaao Li, Rong Luo and Bo Su.
  \href{https://arxiv.org/abs/2608.18725}{\emph{Reduction operations and structural characterizations of $S^1$-flows in graphs}}.
  arXiv:2608.18725 (2026).}
\expandafter\def\csname paper@MMRT23\endcsname{%
  Davide Mattiolo, Giuseppe Mazzuoccolo, Jozef Rajn\'ik and Gloria Tabarelli.
  \href{https://doi.org/10.1007/s40879-023-00694-1}{\emph{On $d$-dimensional nowhere-zero $r$-flows on a graph}}.
  Eur.~J.~Math. \textbf{9} (2023), Article~101.}
\expandafter\def\csname paper@MMRT26\endcsname{%
  Davide Mattiolo, Giuseppe Mazzuoccolo, Jozef Rajn\'ik and Gloria Tabarelli.
  \href{https://ajc.maths.uq.edu.au/pdf/94/ajc_v94_p376.pdf}{\emph{Geometric description of $d$-dimensional flows of a graph}}.
  Australas.~J.~Combin. \textbf{94} (2026), 376--384.}
\expandafter\def\csname paper@Sp28\endcsname{%
  Emanuel Sperner.
  \href{https://doi.org/10.1007/BF02940617}{\emph{Neuer Beweis f\"ur die Invarianz der Dimensionszahl und des Gebietes}}.
  Abh. Math. Sem. Univ. Hamburg \textbf{6} (1928), 265--272.}
\expandafter\def\csname paper@Th14\endcsname{%
  Carsten Thomassen.
  \href{https://doi.org/10.1016/j.jctb.2014.02.012}{\emph{Group flow, complex flow, unit vector flow, and the $(2+\varepsilon)$-flow conjecture}}.
  J.~Combin. Theory Ser.~B \textbf{108} (2014), 81--91.}
\expandafter\def\csname paper@Ul26a\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2611.01495v5}{\emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs}}.
  Hexagon preprint 2611.01495v5 (2026).}
\expandafter\def\csname paper@Ul26b\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.10964v1}{\emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs (unfurled edition)}}.
  Hexagon preprint 2612.10964v1 (2026).}
\expandafter\def\csname paper@Ul27\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2701.04576v1}{\emph{Graph Puzzles II.2-preview: $S^2$-flows on bridgeless graphs (Morse edition)}}.
  Hexagon 2701.04576v1 (2027). \href{https://github.com/gexahedron/unit-vector-flows-lean/tree/e29904bbc24f2279b2d89a7d7963663550e7bccb/MorseEdition}{Lean formalization}.}
\expandafter\def\csname paper@WCLZ15\endcsname{%
  Yi Wang, Jian Cheng, Rong Luo and Cun-Quan Zhang.
  \href{https://doi.org/10.1137/151006329}{\emph{Vector flows and integer flows}}.
  SIAM J.~Discrete Math. \textbf{29} (2015), 2166--2178.}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\be}{\mathbf e}
\newcommand{\cO}{\mathcal O}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cA}{\mathcal A}
\newcommand{\cU}{\mathcal U}
\newcommand{\cK}{\mathcal K}
\newcommand{\cB}{\mathcal B}
\newcommand{\cN}{\mathcal N}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cV}{\mathcal V}
\crefname{equation}{}{}
\allowdisplaybreaks[2]

\title[Graph Puzzles II.2-preview: S2-flows on bridgeless graphs (elementary edition)]%
  {Graph Puzzles II.2-preview:\\ \texorpdfstring{$S^2$}{S2}-flows on bridgeless graphs \mbox{(elementary edition)}}
\author{Nikolay Ulyanov}
\date{5 January 2027}
\hypersetup{
  pdftitle={Graph Puzzles II.2-preview: S2-flows on bridgeless graphs (elementary edition)},
  pdfauthor={Nikolay Ulyanov},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove Jain's conjecture that every bridgeless graph has a flow of unit
vectors in $\R^3$. Other proofs use Lagrangian Floer theory or, in the Morse edition,
finite-dimensional Morse theory. We use linear algebra, calculus in
Euclidean spaces, compactness and a lemma of Sperner type on grid colourings.
We replace each edge by a long path and label the vertices by unit quaternions.
The energy is the sum of $1-p\cdot q$ over adjacent labels $p,q$. When the
neighbour sum at each vertex is a multiple of its label, we obtain a flow
constant along each path. If the energy is small and the associated quadratic
form has sufficiently many nonpositive eigenvalues, all flow values have
length close to one after a common rescaling. In the absence of such a
labelling, energy-decreasing moves would deform the low-energy labellings
into finitely many Lipschitz images of low-dimensional sets. The grid lemma
rules this out for a family of paths made of semicircles with independent
directions. The proof allows prescribed rotations at the heads of edges.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}\label{sec:intro}

\narrowmeasure
Jain \bothcite{Ja07} conjectured that every bridgeless graph has a flow
whose values are unit vectors in $\R^3$. The conjecture was proved in
\bothcite{Ul26a} by Lagrangian Floer theory, and \bothcite{Ul26b} gives a
second proof by a count of pseudoholomorphic strips. Chengxing Li, Jiaao Li, Bo Su and Zhengyi Zhou independently found a
proof by Lagrangian Floer theory (Jiaao Li and Rong Luo, private
communication). We prove it with
linear algebra, calculus in Euclidean spaces, compactness and a
combinatorial lemma on colourings of a grid. All graphs considered are
finite and may have loops and parallel edges. Fix an orientation of a graph
$G=(V,E)$, and let $S^d=\{x\in\R^{d+1}:\norm{x}=1\}$ be the unit sphere of
dimension $d$. An \emph{$S^d$-flow} on $G$, also called a unit vector flow,
is a map $x:E\to S^d$ that satisfies the conservation equation
\begin{equation}\label{eq:kirchhoff}
  \sum_{e\text{ out of }v}x(e)-\sum_{e\text{ into }v}x(e)=0
\end{equation}
at every vertex $v\in V$; a loop at $v$ occurs in both sums. Reversing an
edge and negating its value preserves \eqref{eq:kirchhoff}, so the existence
of an $S^d$-flow is independent of the orientation. In these terms the
conjecture of Jain reads as follows.

\begin{conjecture}[Jain {\citep{Ja07}}]\label{conj:jain}
Every bridgeless graph has an $S^2$-flow.
\end{conjecture}

\Needspace{5\baselineskip}
It is now the following theorem, of which we give a new proof.

\begin{theorem}[{\citep{Ul26a}}]\label{thm:main}
Every bridgeless graph has an $S^2$-flow.
\end{theorem}

Proposition~3 of Thomassen \bothcite{Th14} gives a flow with values in a
set of six vectors of length $\sqrt2$ in $\R^3$, and hence an $S^2$-flow,
on every graph that is the union of three even subgraphs such that each
edge lies in exactly two of them; among the cubic graphs these are the
graphs with a proper $3$-edge-colouring. By the proof of Proposition~6 of Bermond,
Jackson and Jaeger \bothcite{BJJ83}, every bridgeless graph has seven even
subgraphs such that each edge lies in exactly four of them, and Thomassen
\citep[p.~89]{Th14} notes that this gives an $S^6$-flow on every bridgeless
graph. The proofs of \Cref{thm:main} in
\citep{Ul26a} and \citep{Ul26b} reduce it to loopless cubic graphs. For
such a graph the $S^2$-flows are the intersection points of two Lagrangian
submanifolds of a product of two-spheres. That the two submanifolds meet
follows in \citep{Ul26a} from the nonvanishing of a Floer cohomology group
of the pair, and in \citep{Ul26b} from a count of pseudoholomorphic strips
with weights in a field of characteristic two. The proof given here treats
all vertex degrees alike. Its topological ingredient is a statement on
colourings of the points of a grid, \Cref{lem:grid}. It belongs to the
family of the lemma of Sperner \bothcite{Sp28}: the points of a grid in
dimension $d+1$ receive $d+1$ colours, and the monotone lattice paths on the
boundary that carry all colours are counted with signs.

The same proof gives a version of \Cref{thm:main} in which the value of each
edge is rotated at the head of the edge. Let $G=(V,E)$ be a graph with an
orientation, and let a rotation $R_e\in\SO(3)$ be given for every edge
$e\in E$. We consider maps $x:E\to\R^3$ that satisfy
\begin{equation}\label{eq:rotated}
  \sum_{e\text{ out of }v}x(e)-\sum_{e\text{ into }v}R_ex(e)=0
\end{equation}
at every vertex $v\in V$; a loop $e$ at $v$ contributes $x(e)-R_ex(e)$. \par
\Needspace{8\baselineskip}
The rotation theorem follows from Lemma~2.1 and
Corollary~6.1 of \citep{Ul26a}. The Morse edition \bothcite{Ul27} proves it by
finite-dimensional Morse theory. We give an elementary proof of the
following result.

\begin{theorem}\label{thm:rot}
Let $G=(V,E)$ be a bridgeless graph with an orientation, and let
$R_e\in\SO(3)$ for every $e\in E$. Then there are unit vectors $x(e)\in S^2$,
$e\in E$, that satisfy \eqref{eq:rotated} at every vertex $v\in V$.
\end{theorem}

To deduce this from the cubic case, omit isolated vertices and replace
each vertex of degree $d$ by a cycle of length $d$, using a digon for
$d=2$. Attach the $d$ incidences to distinct vertices of the cycle,
including the two incidences of any loop. The resulting graph is loopless
and cubic. It is bridgeless since each new edge lies on its cycle and
each old edge lies on a cycle lifted from $G$. Give the new edges the
identity rotation and keep the prescribed rotations on the old edges.
Apply Corollary~6.1 of \citep{Ul26a} and sum the equations round each
new cycle. The new terms cancel, leaving \eqref{eq:rotated} even for loops.

\Cref{thm:main} is the case of \Cref{thm:rot} in which every $R_e$ is the
identity. The group $\SO(3)$ cannot be replaced by the orthogonal group in
\Cref{thm:rot}, as the graph with two vertices and three parallel edges
shows \citep[Section~6.1]{Ul26a}. Reversing an edge $e$ and replacing $R_e$
by $R_e^{-1}$ and $x(e)$ by $-R_ex(e)$ preserves \eqref{eq:rotated}. It
therefore suffices to prove \Cref{thm:rot} for one orientation of $G$, and
we may treat the components of $G$ separately.

\subsection*{Related work}

Houdrouge, Miraftab and Morin \bothcite[-5.25cm]{HMM26} characterise the cubic
graphs with an $S^2$-flow by immersions in the sphere that map edges to arcs of great circles and in
which the three edges at each vertex meet at equal angles. They construct
$S^2$-flows on the Petersen graph and on a family that contains many
generalised Petersen graphs, and they show that the class of cubic graphs
with an $S^2$-flow is closed under a composition operation. Wang, Cheng,
Luo and Zhang \bothcite[-5.15cm]{WCLZ15} prove that a graph with an $S^1$-flow of
rank at most $2$ has a nowhere-zero $3$-flow. Li, Li, Luo and Su
\bothcite[-3.15cm]{LLLS26b} develop reduction operations for $S^1$-flows and
characterise the graphs with an $S^1$-flow in two classes of graphs.

Mattiolo, Mazzuoccolo, Rajn\'ik and Tabarelli \bothcite[-1.85cm]{MMRT23} introduce
$d$-dimensional nowhere-zero $r$-flows, which are flows with values in
$\R^d$ of Euclidean norm in $[1,r-1]$, and the $d$-dimensional flow number
$\phi_d(G)$, the infimum of the numbers $r\ge2$ for which $G$ has such a
flow. In \bothcite[-1.05cm]{MMRT26} the same authors describe the flows that come
from cycle double covers. G\'aborik, Kurz, Mazzuoccolo, Rajn\'ik and Rieg
\bothcite{GKMRR25} study the analogous flow numbers for the Manhattan and
Chebyshev norms. Li, Li, Luo and Su \bothcite{LLLS26a} treat $p$-norms in
every dimension and prove that $\phi_3(G)\le1+\sqrt2$ for every bridgeless
graph $G$. By \Cref{thm:main}, $\phi_d(G)=2$ for every bridgeless graph $G$
and every $d\ge3$.

\subsection*{Outline of the proof}

Let $G$ be connected with $n$ vertices and $m\ge1$ edges. For an even integer $k\ge2$ we replace every edge of $G$ by a path with $N=16mk^2$ edges and
label the vertices of the resulting graph by unit quaternions, that is, by
points of $S^3$. The energy $E$ of a labelling is the sum of $1-p\cdot q$
over the pairs $p$, $q$ of labels of adjacent vertices, where the label at
the head of each edge $e$ of $G$ is first transformed by a rotation of $S^3$
that fixes the point $1$ and acts on the imaginary quaternions as
$R_e^{-1}$. A labelling is balanced if at every vertex the sum of the labels
of the neighbours, transformed in this way, is a real multiple of its label.

For a balanced labelling, the imaginary parts of the quaternions $\bar pq$,
taken over the pairs of consecutive labels $p$, $q$ along a path, coincide,
and the resulting vectors $y(e)\in\R^3$, one for each edge $e$ of $G$,
satisfy \eqref{eq:rotated} (\Cref{lem:flow}). If the energy is less than $1/2$, along the
path of $e$ the labels advance on a great circle by a constant angle
$\theta_e$, and $\abs{y(e)}=\sin\theta_e$.

A balanced labelling $q$ carries a quadratic form $Q_q$ such that
$E(q')=E(q)+\frac12Q_q(q'-q)$ for every labelling $q'$
(\Cref{lem:identity}). Put $a=\pi/(16mk)$, and let $E_0$ be the energy of a
labelling in which all consecutive labels enclose the angle $a$. The vectors
$y(e)/a$ are close to unit vectors if the
balanced labelling has two properties: its energy is at most $E_0$, and the
restriction of $Q_q$ to the families of vectors orthogonal to the labels has
at least $2km$ nonpositive eigenvalues. The first property bounds $\sum_e\sin^2\theta_e$
from above. For the second, the form decomposes along the paths once the
labels of the vertices of $G$ are fixed, and on the path of $e$ the number
of its nonpositive eigenvalues is twice the number of multiples of $\pi$ in
the interval $(0,N\theta_e]$. The second property therefore bounds
$\sum_e\theta_e$ from below. The two bounds give
$\sum_e(\abs{y(e)}/a-1)^2<(3n+1)/k$ (\Cref{prop:lengths}), and a limit over
$k$ proves \Cref{thm:rot}.

It remains to find a balanced labelling with the two properties, and we
argue by contradiction. Two kinds of moves decrease the energy. A neighbour
move replaces one label by the normalised sum of the transformed labels of
its neighbours; only the balanced labellings are fixed by all neighbour
moves. Near a balanced labelling $q$ the energy is convex in the directions
of the positive eigenvalues of $Q_q$, and a local move minimises the energy
in these directions. The minimisers lie in a Lipschitz image of a ball whose
dimension is the number of nonpositive eigenvalues of $Q_q$.

\bodypassage
If this number
were less than $2km$ for every balanced labelling of energy at most $E_0$,
finitely many rounds of moves would deform the set $X$ of all labellings of
energy at most $E_0$, inside itself, into finitely many Lipschitz images of
bounded sets of dimension less than $2km$ (\Cref{prop:collapse}).

This contradicts a property of a family of labellings parametrised by a
product of $km$ two-spheres. In a member of the family every vertex of $G$
has the label $1$, and the labels along each path run through $k$
semicircles between $1$ and $-1$, each in a direction $u\in S^2$ of its
own. All members have energy $E_0$. A closed walk in $G$ that traverses
every edge, and each edge only in its direction, turns a labelling in $X$
into a closed curve in $S^3$, and the evaluation of the curve at $km$
independent times is a Lipschitz map to $(S^3)^{km}$. However the family is
deformed inside $X$, its closed curves, evaluated at all times, still fill
$(S^3)^{km}$ (\Cref{prop:onto}); this is where the lemma on grids enters.
Lipschitz images of sets of dimension less than $3km$ cannot fill
$(S^3)^{km}$.

\Cref{sec:prelim} recalls the quaternions and constructs the closed walk.
\Cref{sec:labellings} introduces the energy, the balanced labellings and
the vectors $y(e)$, and \Cref{sec:small} proves the estimate for the
lengths. \Cref{sec:family} contains the family, the lemma on grids and
\Cref{prop:onto}. \Cref{sec:moves} constructs the moves, and
\Cref{sec:proof} completes the proofs of \Cref{thm:main,thm:rot}.

\Needspace{6\baselineskip}
\section{Quaternions and a closed walk}\label{sec:prelim}

We identify $\R^4$ with the algebra $\HH$ of quaternions and $\R^3$ with the
space of imaginary quaternions. A quaternion is a sum $p=s+u$ with
$s=\re p\in\R$ and $u=\im p\in\R^3$, and
\[
  (s+u)(t+v)=(st-u\cdot v)+(sv+tu+u\times v),
\]
where $\times$ is the vector product of $\R^3$ and the dot denotes the
Euclidean inner product. The conjugate of $p=s+u$ is $\bar p=s-u$. It
satisfies $\overline{pq}=\bar q\,\bar p$ and $\bar pp=\abs{p}^2$, where
$\abs{p}$ is the Euclidean norm, so that $\abs{pq}=\abs{p}\abs{q}$, and the
Euclidean inner product of $\R^4$ is $p\cdot q=\re(\bar pq)$. The unit
quaternions form the sphere $S^3$, and $S^2=S^3\cap\R^3$. For $p,q\in\HH$ we
put
\[
  J(p,q)=\im(\bar pq)\in\R^3,\qquad\text{so that}\qquad
  J(s+u,t+v)=sv-tu-u\times v.
\]
The following lemma collects the properties of $J$ that we use.

\begin{lemma}\label{lem:J}
Let $p,q\in\HH$.
\begin{enumerate}
\item The map $J$ is bilinear over $\R$, and $J(q,p)=-J(p,q)$. In particular
$J(p,tp)=0$ for every $t\in\R$.
\item $\abs{J(p,q)}^2=\abs{p}^2\abs{q}^2-(p\cdot q)^2$.
\item For a unit quaternion $g$, the map $c_g:\HH\to\HH$, $c_g(p)=gp\bar g$,
is linear and orthogonal, fixes $1$, maps $\R^3$ to itself, and satisfies
$J(c_g(p),c_g(q))=c_g(J(p,q))$.
\item For $n\in S^2$ and $\alpha\in\R$, the restriction of $c_g$ with
$g=\cos\alpha+n\sin\alpha$ to $\R^3$ is the rotation about the axis $n$ by
the angle $2\alpha$. Every element of $\SO(3)$ arises in this way with
$0\le\alpha\le\pi/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The product of quaternions is bilinear over $\R$, and the quaternion
$\bar qp$ is the conjugate of $\bar pq$. This gives (i). Since
$\abs{\bar pq}=\abs{p}\abs{q}$ and $\re(\bar pq)=p\cdot q$, (ii) follows.
For (iii), $\abs{gp\bar g}=\abs{p}$, so $c_g$ is orthogonal, and $c_g(1)=1$,
so $c_g$ preserves the orthogonal complement $\R^3$ of $1$ and commutes with
$\re$ and $\im$. As
$\overline{c_g(p)}\,c_g(q)=g\bar p\bar gg q\bar g=c_g(\bar pq)$, we obtain
$J(c_g(p),c_g(q))=c_g(J(p,q))$. For (iv), the quaternion $g$ commutes with
$n$, so $c_g(n)=n$. For $v\in\R^3$ orthogonal to $n$ we have
$nv=-vn=n\times v$ and $nvn=v$, hence
\[
  c_g(v)=(\cos\alpha+n\sin\alpha)\,v\,(\cos\alpha-n\sin\alpha)
  =v\cos2\alpha+(n\times v)\sin2\alpha.
\]
Every element of $\SO(3)$ is a rotation about an axis. Two rotations about
$n$ and about $-n$ whose angles have the sum $2\pi$ coincide, so the angle
can be taken in $[0,\pi]$.
\end{proof}

For every edge $e$ we fix $n_e\in S^2$ and $\alpha_e\in[0,\pi/2]$ such that
$R_e$ is the rotation about $n_e$ by the angle $2\alpha_e$, and for
$\tau\in[0,1]$ we put
\[
  g_e^\tau=\cos(\tau\alpha_e)+n_e\sin(\tau\alpha_e),\qquad
  U_e^\tau(p)=\overline{g_e^\tau}\,p\,g_e^\tau,\qquad U_e=U_e^1.
\]
By \Cref{lem:J}(iii), every $U_e^\tau$ is an orthogonal map of $\HH$ that
fixes $1$, and $U_e^0=\id$. By \Cref{lem:J}(iv), $U_e^\tau$ acts on $\R^3$
as the rotation about $n_e$ by the angle $-2\tau\alpha_e$. As $\tau$
varies, a point $u$ of $\R^3$ therefore moves on a circle of radius at most
$\abs{u}$, and since $2\alpha_e\le\pi$,
\begin{equation}\label{eq:Ulip}
  \abs{U_e^\tau p-U_e^{\tau'}p}\le\pi\abs{\tau-\tau'}\abs{p}
  \qquad(p\in\HH,\ \tau,\tau'\in[0,1]).
\end{equation}
The inverse of $U_e$ is $c_g$ with $g=g_e^1$, which restricts to $R_e$ on
$\R^3$. Hence \Cref{lem:J}(iii) gives
\begin{equation}\label{eq:Jrot}
  J(U_e^{-1}p,U_e^{-1}q)=R_eJ(p,q)\qquad(p,q\in\HH).
\end{equation}

\Needspace{5\baselineskip}
A \emph{circuit} is a connected $2$-regular subgraph; a loop with its vertex
is a circuit. The next lemma provides the closed walk that is used in
\Cref{sec:family}.

\begin{lemma}\label{lem:walk}
Let $G$ be a connected bridgeless graph with at least one edge. Then $G$ has
an orientation and a closed walk that traverses every edge at least once
and every edge only in its direction.
\end{lemma}

\begin{proof}
Every edge of a bridgeless graph lies on a circuit. Fix an orientation of
$G$, choose circuits $C_1,\dots,C_r$ whose union contains all edges, and
choose a direction of traversal for each of them. Let
$\chi_i\in\{0,1,-1\}^E$ have the value $1$ on the edges that $C_i$
traverses forwards, $-1$ on those it traverses backwards, and $0$
elsewhere. Every $\chi_i$ satisfies \eqref{eq:kirchhoff} at every vertex,
and so does $c=\sum_{i=1}^r2^{i-1}\chi_i$. If $i$ is the largest index with
$e\in C_i$, then $\abs{c(e)}\ge2^{i-1}-\sum_{j<i}2^{j-1}=1$. Reversing the
edges $e$ with $c(e)<0$ and changing the sign of $c$ on them, we obtain an
orientation of $G$ and a map $c:E\to\{1,2,\dots\}$ that satisfies
\eqref{eq:kirchhoff}. The directed graph that has $c(e)$ parallel copies of
every edge $e$ is connected, and at each of its vertices the in-degree
equals the out-degree. It therefore has an Euler tour, which is a closed
walk in $G$ that traverses every edge $e$ exactly $c(e)$ times, always in
the direction of $e$.
\end{proof}

\Needspace{8\baselineskip}
\section{Labellings of a subdivided graph}\label{sec:labellings}

Throughout \Cref{sec:labellings,sec:small,sec:family,sec:moves,sec:proof},
$G=(V,E)$ is a connected bridgeless graph with $n$ vertices and $m\ge1$
edges, oriented as in \Cref{lem:walk}, and $W=(e_1,\dots,e_L)$ is the
closed walk of that lemma, so that the head of $e_i$ is the tail of
$e_{i+1}$ for $i<L$ and the head of $e_L$ is the tail of $e_1$. We write
$c(e)\ge1$ for the number of indices $i$ with $e_i=e$. Rotations
$R_e\in\SO(3)$, $e\in E$, are given, and $U_e^\tau$ and $U_e$ are the maps
of \Cref{sec:prelim}. We fix an even integer $k\ge2$ and put
\begin{equation}\label{eq:param}
  K=km,\qquad N=16mk^2,\qquad a=\frac{\pi}{16mk},\qquad\text{so that}\quad
  Na=k\pi.
\end{equation}

Let $G_N$ be the graph obtained from $G$ by replacing every edge $e$, from
$v$ to $w$ say, by a path $x_{e,0}=v,x_{e,1},\dots,x_{e,N}=w$ with $N$ edges
and $N-1$ new vertices; for a loop this path is closed. The graph $G_N$ has
no loops and no parallel edges. Let $V_N$ be its vertex set. A
\emph{labelling} is a point $q=(q_i)_{i\in V_N}$ of the compact set
$M=(S^3)^{V_N}$ in the Euclidean space $(\R^4)^{V_N}$, on which we use the
inner product $\inner{q}{q'}=\sum_iq_i\cdot q'_i$ and the norm
$\abs{q}=\inner{q}{q}^{1/2}$. For $q\in(\R^4)^{V_N}$ and an edge $e$ of $G$
from $v$ to $w$ we define the \emph{labels along $e$} by
\[
  \ell_{e,0}=q_v,\qquad \ell_{e,j}=q_{x_{e,j}}\quad(1\le j\le N-1),\qquad
  \ell_{e,N}=U_eq_w.
\]
They depend linearly on $q$. The \emph{energy} of a labelling $q$ is
\begin{equation}\label{eq:energy}
  E(q)=\sum_{e\in E}\sum_{j=0}^{N-1}\bigl(1-\ell_{e,j}\cdot\ell_{e,j+1}\bigr).
\end{equation}
Every summand lies in $[0,2]$. Let $A$ be the linear map of $(\R^4)^{V_N}$
given by
\begin{equation}\label{eq:A}
\begin{aligned}
  (Aq)_{x_{e,j}}&=\ell_{e,j-1}+\ell_{e,j+1}\qquad(1\le j\le N-1),\\
  (Aq)_v&=\sum_{e\text{ out of }v}\ell_{e,1}+\sum_{e\text{ into }v}U_e^{-1}\ell_{e,N-1}
\end{aligned}
\end{equation}
for $e\in E$ and $v\in V$. The vector $(Aq)_i$ does not depend on $q_i$.
Since $\ell_{e,N-1}\cdot U_eq'_w=U_e^{-1}\ell_{e,N-1}\cdot q'_w$, we have
\[
  \inner{Aq}{q'}=\sum_{e\in E}\sum_{j=0}^{N-1}
  \bigl(\ell_{e,j}\cdot\ell'_{e,j+1}+\ell'_{e,j}\cdot\ell_{e,j+1}\bigr)
\]
for all $q,q'\in(\R^4)^{V_N}$, where $\ell'_{e,j}$ are the labels of $q'$
along $e$. Thus $A$ is symmetric, and
\begin{equation}\label{eq:EA}
  E(q)=mN-\tfrac12\inner{Aq}{q}\qquad(q\in M).
\end{equation}

We call a labelling $q$ \emph{balanced} if for every $i\in V_N$ there is a
real number $t_i$ with $(Aq)_i=t_iq_i$; then $t_i=(Aq)_i\cdot q_i$. For a
balanced labelling $q$ let $Q_q$ be the quadratic form
\begin{equation}\label{eq:Q}
  Q_q(h)=\sum_{i\in V_N}t_i\abs{h_i}^2-\inner{Ah}{h}\qquad(h\in(\R^4)^{V_N}),
\end{equation}
and let $T_q=\{h\in(\R^4)^{V_N}:h_i\cdot q_i=0\text{ for all }i\in V_N\}$, a
linear space of dimension $3\abs{V_N}$. The restriction of $Q_q$ to $T_q$ is
represented by a symmetric linear map of $T_q$, and we write $\nu(q)$ for
the number of its nonpositive eigenvalues, counted with multiplicity. The
eigenvectors with nonpositive eigenvalues span a subspace $T_q^-$ of
dimension $\nu(q)$, those with positive eigenvalues span its orthogonal
complement $T_q^+$ in $T_q$, and
\begin{equation}\label{eq:split}
\begin{gathered}
  Q_q(x+z)=Q_q(x)+Q_q(z),\qquad Q_q(x)\le0,\qquad Q_q(z)\ge\mu\abs{z}^2\\
  (x\in T_q^-,\ z\in T_q^+),
\end{gathered}
\end{equation}
where $\mu>0$ is the least positive eigenvalue; if $T_q^+=0$, any $\mu>0$
will do. A linear subspace of $T_q$ on which $Q_q\le0$ meets $T_q^+$ only in
$0$, so its dimension is at most $\nu(q)$. In the same way, if $T'$ is a
linear subspace of $T_q$, then the dimension of a linear subspace of $T'$
on which $Q_q\le0$ is at most the number of nonpositive eigenvalues of the
restriction of $Q_q$ to $T'$.

\Needspace{6\baselineskip}
The first lemma expresses the energy of all labellings through a balanced
one.

\begin{lemma}\label{lem:identity}
Let $q$ be a balanced labelling. Then
$E(q')=E(q)+\frac12Q_q(q'-q)$ for every labelling $q'$.
\end{lemma}

\begin{proof}
Put $h=q'-q$. Since $\abs{q'_i}=\abs{q_i}=1$, we have
$\abs{h_i}^2=2-2q'_i\cdot q_i=-2h_i\cdot q_i$, so that
$\inner{Aq}{h}=\sum_it_iq_i\cdot h_i=-\frac12\sum_it_i\abs{h_i}^2$. As $A$
is symmetric,
\[
  \inner{Aq'}{q'}=\inner{Aq}{q}+2\inner{Aq}{h}+\inner{Ah}{h}
  =\inner{Aq}{q}-Q_q(h),
\]
and the claim follows from \eqref{eq:EA}.
\end{proof}

\Needspace{7\baselineskip}
The next lemma turns a balanced labelling into a solution of
\eqref{eq:rotated} in vectors of arbitrary length.

\begin{lemma}\label{lem:flow}
Let $q$ be a balanced labelling. For every edge $e\in E$ the vector
$J(\ell_{e,j},\ell_{e,j+1})\in\R^3$ is the same for all $j$ with
$0\le j\le N-1$. If $y(e)$ denotes this vector, then $y:E\to\R^3$ satisfies
\eqref{eq:rotated} at every vertex of $G$.
\end{lemma}

\begin{proof}
Let $1\le j\le N-1$ and $i=x_{e,j}$. By \eqref{eq:A} and
\Cref{lem:J}(i),
\[
  0=J(q_i,t_iq_i)=J(\ell_{e,j},\ell_{e,j-1})+J(\ell_{e,j},\ell_{e,j+1}),
\]
so that $J(\ell_{e,j-1},\ell_{e,j})=J(\ell_{e,j},\ell_{e,j+1})$. Now let
$v\in V$. Then
\[
  0=J(q_v,t_vq_v)=\sum_{e\text{ out of }v}J(q_v,\ell_{e,1})
  +\sum_{e\text{ into }v}J(q_v,U_e^{-1}\ell_{e,N-1}).
\]
For an edge $e$ out of $v$ we have $q_v=\ell_{e,0}$, and its term is
$y(e)$. For an edge $e$ into $v$ we have $q_v=U_e^{-1}\ell_{e,N}$, and by
\eqref{eq:Jrot} its term is
$R_eJ(\ell_{e,N},\ell_{e,N-1})=-R_ey(e)$.
\end{proof}

\notepassage{6}
\Needspace{12\baselineskip}
The unit quaternions form the group $\mathrm{SU}(2)$, and for $R_e=\id$
the energy \eqref{eq:energy} is the sum of $1-p\cdot q$ over the pairs $p$,
$q$ of labels of adjacent vertices of $G_N$. On a periodic lattice in place
of $G_N$ this sum is, up to a constant factor, the functional that is
minimised to fix the Landau gauge in lattice gauge theory when all link
variables are the identity, see (3.2) of Cucchieri and Mendes
\bothcite[-1.0cm]{CM03}. With the rotations $R_e$ the energy has the form of the
functional (34) of \bothcite{CM12} for the Landau background gauge, and the
condition (38) of \citep{CM12} for a stationary point reads as the
conservation equation of \Cref{lem:flow}.

\Needspace{6\baselineskip}
\section{Balanced labellings of small energy}\label{sec:small}

Let
\[
  E_0=mN(1-\cos a)
\]
be the energy of a labelling in which all consecutive labels along all
edges enclose the angle $a$. Since $1-\cos a\le a^2/2$ and $Na=k\pi$,
\begin{equation}\label{eq:E0}
  E_0\le\frac{mNa^2}{2}=\frac{mk\pi a}{2}=\frac{\pi^2}{32}<\frac12.
\end{equation}

\Needspace{6\baselineskip}
The first lemma shows that a balanced labelling of small energy advances
along every edge by a constant angle on a great circle.

\begin{lemma}\label{lem:shape}
Let $q$ be a balanced labelling with $E(q)<\frac12$. For every edge
$e\in E$ there are an angle $\theta_e\in[0,\pi/3)$ and orthonormal vectors
$p_e,r_e\in\R^4$ such that
\[
  \ell_{e,j}=p_e\cos(j\theta_e)+r_e\sin(j\theta_e)\qquad(0\le j\le N),
\]
and $t_{x_{e,j}}=2\cos\theta_e$ for $1\le j\le N-1$. Consequently
$E(q)=N\sum_{e\in E}(1-\cos\theta_e)$, and the vectors of \Cref{lem:flow}
have length $\abs{y(e)}=\sin\theta_e$.
\end{lemma}

\begin{proof}
All summands of \eqref{eq:energy} are nonnegative, so each is less than
$\frac12$ and $\ell_{e,j}\cdot\ell_{e,j+1}>\frac12$ for all $e$ and $j$.
Fix $e$ and write $\ell_j=\ell_{e,j}$. For $1\le j\le N-1$ and
$t=t_{x_{e,j}}$ we have $\ell_{j-1}+\ell_{j+1}=t\ell_j$ by \eqref{eq:A},
hence $t=\ell_j\cdot\ell_{j-1}+\ell_j\cdot\ell_{j+1}>1$. Taking the norm of
$\ell_{j+1}=t\ell_j-\ell_{j-1}$ gives $1=t^2-2t\,\ell_j\cdot\ell_{j-1}+1$,
so $t=2\ell_j\cdot\ell_{j-1}$, and in the same way
$t=2\ell_j\cdot\ell_{j+1}$. Therefore $\ell_j\cdot\ell_{j+1}$ has the same
value for $0\le j\le N-1$. This value is $\cos\theta_e$ for a unique
$\theta_e\in[0,\pi/3)$, and
\[
  \ell_{j+1}=2\cos\theta_e\,\ell_j-\ell_{j-1}\qquad(1\le j\le N-1).
\]
Put $p_e=\ell_0$. If $\theta_e>0$, put
$r_e=(\ell_1-\ell_0\cos\theta_e)/\sin\theta_e$, a unit vector orthogonal to
$p_e$; if $\theta_e=0$, let $r_e$ be any unit vector orthogonal to $p_e$.
The sequence $p_e\cos(j\theta_e)+r_e\sin(j\theta_e)$ satisfies the same
recurrence and agrees with $\ell_j$ for $j=0,1$, so it equals $\ell_j$ for
all $j$. The formula for $E(q)$ follows from \eqref{eq:energy}, and
$\abs{y(e)}^2=1-\cos^2\theta_e$ by \Cref{lem:J}(ii).
\end{proof}

\Needspace{7\baselineskip}
The next lemma bounds $\nu(q)$ in terms of the angles $\theta_e$.

\begin{lemma}\label{lem:index}
Let $q$ be a balanced labelling with $E(q)<\frac12$, and let $\theta_e$,
$e\in E$, be the angles of \Cref{lem:shape}. Then
\[
  \nu(q)\le3n+2\sum_{e\in E}\floor{N\theta_e/\pi}.
\]
\end{lemma}

\begin{proof}
Let $T_0$ be the space of all $h\in T_q$ with $h_v=0$ for every $v\in V$.
It has codimension $3n$ in $T_q$, so $\dim(T_q^-\cap T_0)\ge\nu(q)-3n$, and
$Q_q\le0$ on $T_q^-\cap T_0$. It therefore suffices to show that the
restriction of $Q_q$ to $T_0$ has exactly $2\sum_e\floor{N\theta_e/\pi}$
nonpositive eigenvalues.

For $h\in T_0$ the labels of $h$ along an edge $e$ are $0$, $h_{x_{e,1}}$,
\dots, $h_{x_{e,N-1}}$, $0$. Hence $Q_q(h)=\sum_{e\in E}Q_e(h)$ by
\eqref{eq:Q} and \Cref{lem:shape}, where, with $h_j=h_{x_{e,j}}$,
\[
  Q_e(h)=2\cos\theta_e\sum_{j=1}^{N-1}\abs{h_j}^2
  -2\sum_{j=1}^{N-2}h_j\cdot h_{j+1}.
\]
Fix $e$, write $\theta=\theta_e$, $p=p_e$, $r=r_e$, and let $\Pi$ be the
orthogonal complement of the plane spanned by $p$ and $r$. The orthogonal
complement of $\ell_{e,j}$ is spanned by the unit vector
$\tau_j=-p\sin(j\theta)+r\cos(j\theta)$ and by $\Pi$. We write
$h_j=z_j\tau_j+w_j$ with $z_j\in\R$ and $w_j\in\Pi$. As
$\tau_j\cdot\tau_{j+1}=\cos\theta$,
\[
  Q_e(h)=\cos\theta\sum_{j=0}^{N-1}(z_{j+1}-z_j)^2
  +\Bigl(2\cos\theta\sum_{j=1}^{N-1}\abs{w_j}^2
  -2\sum_{j=1}^{N-2}w_j\cdot w_{j+1}\Bigr),
\]
where $z_0=z_N=0$. The first term is positive definite in
$(z_1,\dots,z_{N-1})$, because $\cos\theta>0$. The second term is the sum
over the two coordinates of $\Pi$ of the quadratic form of the symmetric
tridiagonal matrix of order $N-1$ with diagonal entries $2\cos\theta$ and
entries $-1$ next to the diagonal. For $1\le\lambda\le N-1$ the vector with
coordinates $\sin(\lambda\pi j/N)$, $1\le j\le N-1$, is an eigenvector of
this matrix with eigenvalue $2\cos\theta-2\cos(\lambda\pi/N)$. These $N-1$
eigenvalues are distinct, so they are all the eigenvalues. The eigenvalue
with index $\lambda$ is nonpositive if and only if $\lambda\pi/N\le\theta$,
and there are $\floor{N\theta/\pi}$ such indices, because
$N\theta/\pi<N$. Hence $Q_e$ has exactly $2\floor{N\theta_e/\pi}$
nonpositive eigenvalues on the space of the $(h_1,\dots,h_{N-1})$. Since
$T_0$ is the direct sum of these spaces over $e\in E$, the claim follows.
\end{proof}

Farber uses the same splitting and sine eigenvectors in the proof of
Proposition~4 of \bothcite[-1.4cm]{Fa02} for a polygon on a sphere with one vertex
fixed. His functional is the negative perimeter. At the same angle the
transverse matrix in his equation~(3.4) has the opposite sign.

\Needspace{7\baselineskip}
The following proposition combines \Cref{lem:shape,lem:index} with the
bound on the energy.

\begin{proposition}\label{prop:lengths}
Let $q$ be a balanced labelling with $E(q)\le E_0$ and $\nu(q)\ge2K$, and
let $y:E\to\R^3$ be the map of \Cref{lem:flow}. Then $x=y/a$ satisfies
\eqref{eq:rotated} at every vertex of $G$, and
\[
  \sum_{e\in E}\bigl(\abs{x(e)}-1\bigr)^2<\frac{3n+1}{k}.
\]
\end{proposition}

\begin{proof}
The first assertion is \Cref{lem:flow}. By \eqref{eq:E0},
\Cref{lem:shape,lem:index} apply, and $\abs{x(e)}=\sin\theta_e/a$. From
$E(q)\le E_0$ and \Cref{lem:shape} we get
\begin{equation}\label{eq:cosbound}
  \sum_{e\in E}(1-\cos\theta_e)\le m(1-\cos a)\le\frac{ma^2}{2}.
\end{equation}
Since $\sin^2\theta=(1-\cos\theta)(1+\cos\theta)\le2(1-\cos\theta)$, this
gives
\begin{equation}\label{eq:squares}
  \sum_{e\in E}\abs{x(e)}^2\le m.
\end{equation}
By \Cref{lem:index}, $2km\le3n+(2N/\pi)\sum_e\theta_e$, and as
$km\pi/N=ma$,
\[
  \sum_{e\in E}\theta_e\ge ma-\frac{3n\pi}{2N}.
\]
For $0\le\theta<\pi/3$ we have $\sin\theta\ge\theta\cos\theta$, hence
$\theta-\sin\theta\le\theta(1-\cos\theta)\le2(1-\cos\theta)$. With
\eqref{eq:cosbound} we obtain
$\sum_e\sin\theta_e\ge ma-3n\pi/(2N)-ma^2$, and since $Na=k\pi$,
\begin{equation}\label{eq:sum}
  \sum_{e\in E}\abs{x(e)}\ge m-\frac{3n}{2k}-ma.
\end{equation}
By \eqref{eq:squares} and \eqref{eq:sum},
\begin{align*}
  \sum_{e\in E}\bigl(\abs{x(e)}-1\bigr)^2
  &=\sum_{e\in E}\abs{x(e)}^2-2\sum_{e\in E}\abs{x(e)}+m\\
  &\le\frac{3n}{k}+2ma=\frac{3n}{k}+\frac{\pi}{8k}<\frac{3n+1}{k}.\qedhere
\end{align*}
\end{proof}

\Needspace{8\baselineskip}
\section{A family of labellings and a lemma on grids}\label{sec:family}

Let $X=\{q\in M:E(q)\le E_0\}$, a compact set. By \eqref{eq:E0}, for
$q\in X$ every summand of \eqref{eq:energy} is less than $\frac12$, so that
\begin{equation}\label{eq:half}
  \ell_{e,j}\cdot\ell_{e,j+1}>\tfrac12\qquad(q\in X,\ e\in E,\ 0\le j\le N-1).
\end{equation}
A map $\psi$ from a subset $\Omega$ of a Euclidean space to a Euclidean
space is \emph{Lipschitz} if there is a constant $C$ with
$\abs{\psi(x)-\psi(x')}\le C\abs{x-x'}$ for all $x,x'\in\Omega$.
Compositions of Lipschitz maps are Lipschitz. For $c>0$ the map
$v\mapsto v/\abs{v}$ is Lipschitz on the set of all vectors $v$ with
$\abs{v}\ge c$, with the constant $2/c$. We regard $M$ as a subset of
$(\R^4)^{V_N}$ and $(S^3)^K$ as a subset of $(\R^4)^K$.

\subsection{The closed curve of a labelling}

For unit vectors $p,r\in\R^4$ with $p\cdot r\ge0$ and for $\tau\in[0,1]$
let
\[
  \sigma(p,r;\tau)=\frac{p\sin((1-\tau)a)+r\sin(\tau a)}
  {\abs{p\sin((1-\tau)a)+r\sin(\tau a)}}.
\]
The two coefficients are nonnegative and one of them is at least
$\sin(a/2)$, so the norm in the denominator is at least $\sin(a/2)$. Thus
$\sigma$ is a Lipschitz map, and $\sigma(p,r;0)=p$, $\sigma(p,r;1)=r$. If
$p\cdot r=\cos a$, then $r=p\cos a+r'\sin a$ for a unit vector $r'$
orthogonal to $p$, and
\begin{equation}\label{eq:sigma}
  \sigma(p,r;\tau)=p\cos(\tau a)+r'\sin(\tau a),
\end{equation}
because $\sin((1-\tau)a)+\sin(\tau a)\cos a=\sin a\cos(\tau a)$.

For $q\in X$ and an edge $e$ of $G$ from $v$ to $w$ we define a curve
$\lambda_{q,e}:[0,2]\to S^3$ from $q_v$ to $q_w$ by
\[
  \lambda_{q,e}(t)=
  \begin{cases}
  \sigma(\ell_{e,j},\ell_{e,j+1};Nt-j)&\text{if }\tfrac jN\le t\le\tfrac{j+1}N,\ 0\le j\le N-1,\\
  U_e^{2-t}q_w&\text{if }1\le t\le2.
  \end{cases}
\]
The definitions agree at the common points, since
$\ell_{e,N}=U_eq_w=U_e^1q_w$. Let $\gamma_q:[0,2L]\to S^3$ be the curve with
\[
  \gamma_q(2(i-1)+t)=\lambda_{q,e_i}(t)\qquad(1\le i\le L,\ 0\le t\le2).
\]
It is well defined because the head of each edge of the walk $W$ is the
tail of the next one, and for the same reason
\begin{equation}\label{eq:closed}
  \gamma_q(0)=\gamma_q(2L).
\end{equation}
\Needspace{8\baselineskip}
We obtain a map
\[
  \Phi:X\times[0,2L]^K\to(S^3)^K,\qquad
  \Phi(q,t_1,\dots,t_K)=\bigl(\gamma_q(t_1),\dots,\gamma_q(t_K)\bigr).
\]
The next lemma records its regularity.

\begin{lemma}\label{lem:lip}
The map $\Phi$ is Lipschitz.
\end{lemma}

\begin{proof}
It suffices to show that $(q,t)\mapsto\gamma_q(t)$ is Lipschitz on
$X\times[0,2L]$. The interval $[0,2L]$ is the union of the $L(N+1)$
intervals $[2(i-1)+j/N,2(i-1)+(j+1)/N]$ and $[2i-1,2i]$. On the product of
$X$ with an interval of the first kind the map is Lipschitz, because the
labels along $e_i$ depend linearly on $q$, they satisfy \eqref{eq:half},
and $\sigma$ is Lipschitz. On the product of $X$ with an interval of the
second kind it is Lipschitz by \eqref{eq:Ulip}, since $U_e^\tau$ is
orthogonal. Let $C$ be a common Lipschitz constant, and let
$(q,t),(q',t')\in X\times[0,2L]$ with $t\le t'$. Inserting the ends of the
intervals that lie between $t$ and $t'$, we get
$\abs{\gamma_q(t)-\gamma_q(t')}\le C\abs{t-t'}$, and
$\abs{\gamma_q(t')-\gamma_{q'}(t')}\le C\abs{q-q'}$.
\end{proof}

\Needspace{6\baselineskip}
Labellings by elements of $\mathrm{SU}(2)$ with distinct labels at adjacent
vertices are studied by Crowley, Dorpalen-Barry, Henriques and Proudfoot
\bothcite[-0.8cm]{CDHP25}. On an even cycle they negate alternate labels and
join consecutive labels by shortest arcs of great circles (Remark~1.12).
Take $G$ to be a cycle, $W$ a single traversal and $R_e=\id$ for every
edge. For $q\in X$, adjacent labels on $G_N$ have positive inner product,
so negating alternate labels makes adjacent labels distinct. Applied to
this new labelling, their construction recovers $\gamma_q$ up to
reparametrisation and deletion of constant intervals.

\subsection{The family}

Let $B=E\times\{0,1,\dots,k-1\}$, a set with $K$ elements, and let
$P=(S^2)^B$. A point $u$ of $P$ has a component $u_{(e,b)}\in S^2$ for every
$(e,b)\in B$. For $u\in P$ we define a labelling
$\iota(u)$ by $\iota(u)_v=1$ for $v\in V$ and
\begin{multline*}
  \iota(u)_{x_{e,j}}=(-1)^b\cos\bigl((j-bN/k)a\bigr)
  +u_{(e,b)}\sin\bigl((j-bN/k)a\bigr)\\
  \text{for }bN/k\le j\le(b+1)N/k,
\end{multline*}
where $e\in E$, $0\le b\le k-1$ and $1\le j\le N-1$. The number
$N/k=16mk$ is an integer and $(N/k)a=\pi$, so for $j=(b+1)N/k$ the formulas
for $b$ and $b+1$ both give $(-1)^{b+1}$. The same formula gives the
labels along $e$ for $j=0$ and $j=N$: they are $1$ and $(-1)^k=1=U_e(1)$,
because $k$ is even. Thus the labels along $e$ run through $k$ semicircles,
the semicircle with index $b$ leading from $(-1)^b$ to $(-1)^{b+1}$
through $u_{(e,b)}$, and consecutive labels enclose the angle $a$. The
map $\iota:P\to M$ is continuous, and $E(\iota(u))=E_0$ for all $u\in P$, so
that $\iota(P)\subset X$. By \eqref{eq:sigma}, the curve of $\iota(u)$ along
$e$ is
\begin{equation}\label{eq:family-curve}
\begin{gathered}
  \lambda_{\iota(u),e}(t)=(-1)^b\cos\vartheta+u_{(e,b)}\sin\vartheta
  \quad\text{with }\vartheta=\pi(kt-b)\\
  \text{for }\tfrac bk\le t\le\tfrac{b+1}k
\end{gathered}
\end{equation}
and $0\le b\le k-1$, and $\lambda_{\iota(u),e}(t)=U_e^{2-t}(1)=1$ for $1\le t\le2$.
Closed curves that run through an even number of semicircles between a point of a sphere and its antipode, with independent directions, are the values of the maps $f_l$ with odd $l$ in Section~4.2 of Stegemeyer \bothcite[-1.25cm]{St25}, which give rise to completing manifolds for the critical manifolds of the energy of closed curves on the sphere.

We parametrise $S^2$ by a square. Let $I=[-1,1]$ and $n_-=(0,0,-1)$, and
let $\omega:I^2\to S^2$ be the map with $\omega(\zeta)=n_-$ for $\zeta$
on the boundary of $I^2$ and
\[
  \omega(\zeta)=\frac{\bigl(2\xi_1,2\xi_2,1-\abs{\xi}^2\bigr)}{1+\abs{\xi}^2},
  \qquad\xi=\bigl(\tan(\pi\zeta_1/2),\tan(\pi\zeta_2/2)\bigr),
\]
for $\zeta=(\zeta_1,\zeta_2)$ in the open square $(-1,1)^2$. It is
continuous, because $\abs{\xi}$ tends to infinity at the boundary. On the
open square it is the composition of the bijection $\zeta\mapsto\xi$ onto
$\R^2$ with the inverse of the stereographic projection from $n_-$, so it
maps the open square bijectively onto $S^2\setminus\{n_-\}$, and the
inverse map
\[
  \varsigma:S^2\setminus\{n_-\}\to(-1,1)^2,\qquad
  \varsigma(v)=\tfrac2\pi\Bigl(\arctan\frac{v_1}{1+v_3},\arctan\frac{v_2}{1+v_3}\Bigr),
\]
is continuous. For $\zeta\in(I^2)^B$ we write $\omega(\zeta)$ for the point
of $P$ with the components $\omega(\zeta_{(e,b)})$, $(e,b)\in B$.

Let $\cO$ be the set of all $p\in S^3$ with $\im p\ne0$ and
$\im p/\abs{\im p}\ne n_-$. It is open in $S^3$, and
\[
  \kappa_0:\cO\to(-1,1)^2\times(0,\pi),\qquad
  \kappa_0(p)=\bigl(\varsigma(\im p/\abs{\im p}),\arccos\re p\bigr),
\]
is a homeomorphism with inverse
$(\zeta,\vartheta)\mapsto\cos\vartheta+\omega(\zeta)\sin\vartheta$. We call
a point $y=(y_1,\dots,y_K)$ of $(S^3)^K$ \emph{generic} if $y_l\in\cO$ for
all $l$ and, with $\kappa_0(y_l)=(\zeta^l,\varphi_l)$, the two coordinates
of $\zeta^l$ and the number $\varphi_l/\pi$ are irrational for all $l$ and
$\zeta^1,\dots,\zeta^K$ are pairwise distinct. The generic points are dense
in $(S^3)^K$. The next lemma describes the members of the family whose
closed curves pass through the components of a generic point.

\begin{lemma}\label{lem:preimages}
Let $y$ be a generic point of $(S^3)^K$ with
$\kappa_0(y_l)=(\zeta^l,\varphi_l)$, and let $\cZ$ be the set of all
$(\zeta,t)\in(I^2)^B\times[0,2L]^K$ with $\Phi(\iota(\omega(\zeta)),t)=y$.
Then $\cZ$ has $K!\prod_{e\in E}c(e)^k$ elements, and no coordinate of a
point of $\cZ$ is rational. Moreover, for every point
$(\zeta^\circ,t^\circ)$ of $\cZ$ there are a bijection
$\beta:\{1,\dots,K\}\to B$, signs
$\varepsilon_1,\dots,\varepsilon_K\in\{1,-1\}$, exactly $K/2$ of which are
$1$, and open intervals $I_1,\dots,I_K\subset[0,2L]$ with the following
property. The set $\cA$ of all $(\zeta,t)$ with $\zeta\in((-1,1)^2)^B$ and
$t_l\in I_l$ for all $l$ contains $(\zeta^\circ,t^\circ)$, and for all
$(\zeta,t)\in\cA$ and all $l$ the component
$\gamma_{\iota(\omega(\zeta))}(t_l)$ of $\Phi(\iota(\omega(\zeta)),t)$ lies
in $\cO$ and
\begin{equation}\label{eq:coordinates}
  \kappa_0\bigl(\gamma_{\iota(\omega(\zeta))}(t_l)\bigr)
  =\bigl(\zeta_{\beta(l)},\ \varphi_l+\varepsilon_l\pi k(t_l-t^\circ_l)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
We have $y_l=\cos\varphi_l+\omega(\zeta^l)\sin\varphi_l$ with
$0<\varphi_l<\pi$. Let $(\zeta^\circ,t^\circ)\in\cZ$. Since
$y_l\ne\pm1$, the description \eqref{eq:family-curve} of the curves shows
that $t^\circ_l=2(i_l-1)+\tau_l$ for an index $i_l$ with $1\le i_l\le L$
and a number $\tau_l$ with $b_l/k<\tau_l<(b_l+1)/k$ for some
$b_l\in\{0,\dots,k-1\}$. Put
\begin{gather*}
  \beta(l)=(e_{i_l},b_l),\qquad\varepsilon_l=(-1)^{b_l},\\
  I_l=\bigl(2(i_l-1)+b_l/k,\ 2(i_l-1)+(b_l+1)/k\bigr).
\end{gather*}
By \eqref{eq:family-curve}, for every $\zeta\in(I^2)^B$ and every $t$ with
$t_l\in I_l$ for all $l$,
\begin{equation}\label{eq:component}
\begin{gathered}
  \gamma_{\iota(\omega(\zeta))}(t_l)
  =\varepsilon_l\cos\vartheta_l+\omega(\zeta_{\beta(l)})\sin\vartheta_l,\\
  \vartheta_l=\pi\bigl(k(t_l-2(i_l-1))-b_l\bigr)\in(0,\pi).
\end{gathered}
\end{equation}
For $(\zeta,t)=(\zeta^\circ,t^\circ)$ this point is $y_l$; let
$\vartheta^\circ_l$ be the value of $\vartheta_l$ at $t^\circ$. Comparing
the real and the imaginary parts, we get
$\omega(\zeta^\circ_{\beta(l)})=\omega(\zeta^l)$, hence
$\zeta^\circ_{\beta(l)}=\zeta^l$ because $\omega(\zeta^l)\ne n_-$, and
$\vartheta^\circ_l=\varphi_l$ if $\varepsilon_l=1$,
$\vartheta^\circ_l=\pi-\varphi_l$ if $\varepsilon_l=-1$. As the $\zeta^l$
are pairwise distinct, the map $\beta$ is injective, hence bijective.
Therefore every component of $\zeta^\circ$ lies in $(-1,1)^2$, and
$(\zeta^\circ,t^\circ)\in\cA$. Exactly $K/2$ elements $(e,b)$ of $B$ have
an even $b$, because $k$ is even, so exactly $K/2$ of the signs
$\varepsilon_l$ are $1$. The coordinates of $(\zeta^\circ,t^\circ)$ are the
coordinates of the points $\zeta^l$ and the numbers
$t^\circ_l=2(i_l-1)+(b_l+\vartheta^\circ_l/\pi)/k$, which are irrational.
For $(\zeta,t)\in\cA$ the point \eqref{eq:component} lies in $\cO$, and
$\kappa_0$ maps it to $\zeta_{\beta(l)}$ and to
$\arccos(\varepsilon_l\cos\vartheta_l)$, which is $\vartheta_l$ if
$\varepsilon_l=1$ and $\pi-\vartheta_l$ if $\varepsilon_l=-1$. Since
$\vartheta_l=\vartheta^\circ_l+\pi k(t_l-t^\circ_l)$, this is
\eqref{eq:coordinates}.

Conversely, for a bijection $\beta$ and a choice, for every $l$, of an
index $i_l$ such that $e_{i_l}$ is the edge of $\beta(l)$, the equations
above determine exactly one point of $\cZ$, and the point determines
$\beta$ and the indices $i_l$. The edge $e$ equals $e_i$ for $c(e)$ indices
$i$ and occurs in $k$ elements of $B$. Therefore $\cZ$ has
$K!\prod_ec(e)^k$ elements.
\end{proof}

\subsection{A lemma on grids}

Let $d\ge1$ and $g_1,\dots,g_{d+1}\ge1$ be integers, let
\[
  \Gamma=\prod_{i=1}^{d+1}\{0,1,\dots,g_i\}\subset\Z^{d+1},
\]
and let $\be_1,\dots,\be_{d+1}$ be the standard basis of $\Z^{d+1}$. We
write $w_i$ for the coordinate with index $i$ of a point $w\in\Gamma$. A
\emph{chain} is a sequence $(w^0,\dots,w^{d+1})$ of points of $\Gamma$ such
that $w^r-w^{r-1}=\be_{\rho(r)}$, $1\le r\le d+1$, for a permutation $\rho$
of $\{1,\dots,d+1\}$; it is a monotone lattice path that makes one step in
every coordinate direction. For $1\le i\le d+1$ and $0\le h\le g_i$ the
\emph{layer} $\Gamma_i(h)$ consists of the points $w\in\Gamma$ with
$w_i=h$. The \emph{lower facet} $\Gamma_i^0=\Gamma_i(0)$ and the
\emph{upper facet} $\Gamma_i^1=\Gamma_i(g_i)$ are layers. A \emph{chain of
the layer} $\Gamma_i(h)$ is a sequence $(w^0,\dots,w^d)$ of points of
$\Gamma_i(h)$ such that $w^r-w^{r-1}=\be_{\rho(r)}$, $1\le r\le d$, for a
bijection $\rho:\{1,\dots,d\}\to\{1,\dots,d+1\}\setminus\{i\}$. In both
cases $\rho$ is the \emph{step sequence}. The sign $\sgn(s_1,\dots,s_j)$ of
a sequence of pairwise distinct integers is $1$ if the number of pairs
$r<r'$ with $s_r>s_{r'}$ is even and $-1$ if it is odd, and $\sgn(\rho)$ is
the sign of the sequence of the values of $\rho$.

A \emph{colouring} of $\Gamma$ is a map $\chi$ from $\Gamma$ to the set
$\{0,1,\dots,d\}\cup\{\ast\}$; the points $w$ with $\chi(w)=\ast$ are
\emph{blank}. A sequence of $d+1$ points of $\Gamma$ is \emph{rainbow} if
their colours are $0,1,\dots,d$ in some order. The \emph{weight} of a
rainbow chain $(w^0,\dots,w^d)$ of a layer with step sequence $\rho$ is
$\sgn(\rho)\,\sgn(\chi(w^0),\dots,\chi(w^d))$. We write $\Sigma_i(h)$ for
the sum of the weights of the rainbow chains of $\Gamma_i(h)$, and
$\Sigma_i^0=\Sigma_i(0)$, $\Sigma_i^1=\Sigma_i(g_i)$.

\Needspace{7\baselineskip}
The following lemma relates the $2d+2$ numbers that belong to the facets.

\begin{lemma}\label{lem:grid}
Let $\chi$ be a colouring of $\Gamma$. Suppose that whenever deleting one
point from a chain leaves a rainbow sequence, the deleted point is not
blank. Then
\[
  \sum_{i=1}^{d+1}(-1)^i\bigl(\Sigma_i^0-\Sigma_i^1\bigr)=0.
\]
\end{lemma}

\begin{proof}
For a chain $w=(w^0,\dots,w^{d+1})$ with step sequence $\rho$ and for
$0\le r\le d+1$ let $\partial_rw$ be the sequence obtained from $w$ by
deleting $w^r$, and let $\chi(\partial_rw)$ be the sequence of the colours
of its points. Put
$[w,r]=(-1)^r\sgn(\rho)\,\sgn(\chi(\partial_rw))$ if $\partial_rw$ is
rainbow, and $[w,r]=0$ otherwise. We evaluate the sum $S$ of the numbers
$[w,r]$ over all chains $w$ and all $r$ in two ways.

Fix a chain $w$, and suppose that $\partial_rw$ is rainbow for some $r$. By
hypothesis no point of $w$ is blank. The $d+2$ points of $w$ carry all
$d+1$ colours, so exactly one colour occurs twice, at the positions
$r_1<r_2$ say, and $\partial_rw$ is rainbow only for $r=r_1$ and $r=r_2$.
The sequence $\chi(\partial_{r_1}w)$ arises from $\chi(\partial_{r_2}w)$ by
moving one entry past $r_2-r_1-1$ others. Hence
$\sgn(\chi(\partial_{r_1}w))=(-1)^{r_2-r_1-1}\sgn(\chi(\partial_{r_2}w))$
and $[w,r_1]+[w,r_2]=0$. Thus $\sum_r[w,r]=0$ for every chain $w$, and
$S=0$.

Fix $r$ with $0<r<d+1$. Exchanging the values $\rho(r)$ and $\rho(r+1)$ of
the step sequence of a chain $w$ and keeping $w^0$, we obtain a chain
$\tilde w$ that differs from $w$ exactly in the point with index $r$; its
points lie in $\Gamma$, because each of their coordinates is a coordinate
of $w^0$ or of $w^{d+1}$. This defines an involution without fixed points
on the set of chains, the step sequences of $w$ and $\tilde w$ have
opposite signs, and $\partial_r\tilde w=\partial_rw$. Hence
$\sum_w[w,r]=0$.

It remains to evaluate the terms with $r=d+1$ and with $r=0$. Let $w$ be a
chain with step sequence $\rho$, and put $i=\rho(d+1)$. The sequence
$\partial_{d+1}w=(w^0,\dots,w^d)$ is a chain of a layer $\Gamma_i(h)$ with
$h\le g_i-1$, its step sequence is $(\rho(1),\dots,\rho(d))$, and
$\sgn(\rho)=(-1)^{d+1-i}\sgn(\rho(1),\dots,\rho(d))$, because $i$ is
preceded in $\rho$ by the $d+1-i$ integers greater than $i$. Every chain of
a layer $\Gamma_i(h)$ with $h\le g_i-1$ arises in this way from exactly one
chain $w$. Therefore
\[
  \sum_w[w,d+1]=\sum_{i=1}^{d+1}(-1)^{d+1}(-1)^{d+1-i}\sum_{h=0}^{g_i-1}\Sigma_i(h)
  =\sum_{i=1}^{d+1}(-1)^i\sum_{h=0}^{g_i-1}\Sigma_i(h).
\]
In the same way, with $i=\rho(1)$, the sequence
$\partial_0w=(w^1,\dots,w^{d+1})$ is a chain of a layer $\Gamma_i(h)$ with
$h\ge1$. As $i$ is followed in $\rho$ by the $i-1$ integers less than $i$,
we have $\sgn(\rho)=(-1)^{i-1}\sgn(\rho(2),\dots,\rho(d+1))$. Therefore
\[
  \sum_w[w,0]=\sum_{i=1}^{d+1}(-1)^{i-1}\sum_{h=1}^{g_i}\Sigma_i(h).
\]
Adding the two sums, we obtain
$0=S=\sum_i(-1)^i\bigl(\Sigma_i(0)-\Sigma_i(g_i)\bigr)$.
\end{proof}

The chains are the simplices of dimension $d+1$ of a triangulation of the
box $\prod_i[0,g_i]$, and a colouring is a simplicial map from this
triangulation to the simplex with the vertices $0,\dots,d$ and $\ast$. In
these terms \Cref{lem:grid} follows from Theorem~2 of Shashkin
\bothcite[-1.25cm]{Sh94}, which equates the degree of a simplicial map between
oriented pseudomanifolds that maps the boundary to the boundary with the
degree of its restriction to the boundary.

\Needspace{9\baselineskip}
\subsection{Deformations of the family}

We can now show that the closed curves of the family, evaluated at $K$
times, fill $(S^3)^K$ after every deformation of the family inside $X$.

\begin{proposition}\label{prop:onto}
Let $D:X\times[0,1]\to X$ be a continuous map with $D(q,0)=q$ for all
$q\in X$. Then for every $y\in(S^3)^K$ there are $u\in P$ and
$t\in[0,2L]^K$ with $\Phi(D(\iota(u),1),t)=y$.
\end{proposition}

\begin{proof}
Put $d=3K$, fix a bijection $\beta_0:\{1,\dots,K\}\to B$, and let
$\cB=(I^2)^B\times[0,2L]^K\times[0,1]$. We regard $\cB$ as a box in
$\R^{d+1}$ whose coordinates are, in this order, the two coordinates of
$\zeta_{\beta_0(1)}$, \dots, the two coordinates of $\zeta_{\beta_0(K)}$, the
times $t_1,\dots,t_K$, and the parameter $s$. The map
\[
  H:\cB\to(S^3)^K,\qquad H(\zeta,t,s)=\Phi\bigl(D(\iota(\omega(\zeta)),s),t\bigr),
\]
is continuous, hence uniformly continuous. The set of the values
$H(\zeta,t,1)$ is compact, and the generic points are dense in $(S^3)^K$. It
therefore suffices to show that every generic point is of the form
$H(\zeta,t,1)$. Suppose that $y$ is a generic point that is not of this
form.

\emph{Coordinates near $y$.} Let $\kappa=(\kappa_1,\dots,\kappa_d):\cO^K\to\R^d$
map $(p_1,\dots,p_K)$ to the point whose coordinates are, in this order,
the first two coordinates of $\kappa_0(p_1)$, \dots, the first two
coordinates of $\kappa_0(p_K)$, and then the last coordinates of
$\kappa_0(p_1),\dots,\kappa_0(p_K)$. It is a homeomorphism onto the open
box $((-1,1)^2)^K\times(0,\pi)^K$. Put $\hat y=\kappa(y)$, and for
$\epsilon>0$ let $\cN_\epsilon$ be the set of all $p\in\cO^K$ with
$\abs{\kappa_j(p)-\hat y_j}<\epsilon$ for $1\le j\le d$. Fix
$\epsilon_0>0$ such that the closed box of all $\eta\in\R^d$ with
$\abs{\eta_j-\hat y_j}\le\epsilon_0$ for all $j$ lies in the image of
$\kappa$. The preimage $\bar{\cN}$ of this box is a compact subset of
$\cO^K$, and $\kappa$ is uniformly continuous on $\bar{\cN}$. The sets
$\cN_\epsilon$ with $0<\epsilon\le\epsilon_0$ are open neighbourhoods of
$y$, and every neighbourhood of $y$ contains one of them.

\emph{The colourings.} For an integer $g\ge1$ let
$\Gamma=\{0,1,\dots,g\}^{d+1}$, and for $w\in\Gamma$ let $x(w)\in\cB$ be the
point with the coordinates $-1+2w_i/g$ for $i\le2K$, $2Lw_i/g$ for
$2K<i\le3K$, and $w_{d+1}/g$. We colour $\Gamma$ as follows. If
$H(x(w))\notin\cN_{\epsilon_0}$, then $w$ is blank. Otherwise $\chi(w)$ is
the least $j\in\{1,\dots,d\}$ with $\kappa_j(H(x(w)))<\hat y_j$, and
$\chi(w)=0$ if there is no such $j$. We call two points $w,w'$ of $\Gamma$
\emph{close} if $\abs{w_i-w'_i}\le1$ for all $i$. The points of a chain,
and of a chain of a facet, are pairwise close, and the coordinates of
$x(w)$ and $x(w')$ differ by at most $2L/g$ if $w$ and $w'$ are close.

\emph{Step 1.} For every $\epsilon\in(0,\epsilon_0]$ there is an integer
$g(\epsilon)$ with the following property for all $g\ge g(\epsilon)$: if
$w(0),\dots,w(d)\in\Gamma$ are pairwise close and $\chi(w(j))=j$ for
$0\le j\le d$, then $H(x(w(0)))\in\cN_\epsilon$. Indeed, by the uniform
continuity of $H$ and of $\kappa$ on $\bar{\cN}$ there is $g(\epsilon)$
such that for $g\ge g(\epsilon)$ we have
$\abs{\kappa_j(H(x(w)))-\kappa_j(H(x(w')))}<\epsilon$ for all $j$ whenever
$w$ and $w'$ are close and not blank. Since $\chi(w(0))=0$ and
$\chi(w(j))=j$,
\[
  \hat y_j\le\kappa_j(H(x(w(0))))<\kappa_j(H(x(w(j))))+\epsilon<\hat y_j+\epsilon
  \qquad(1\le j\le d).
\]

\bodypassage
\emph{Step 2.} For all sufficiently large $g$ the colouring satisfies the
hypothesis of \Cref{lem:grid}. The closure of $\cN_{\epsilon_0/2}$ is a
compact subset of the open set $\cN_{\epsilon_0}$, so there is $\delta>0$
such that every point of $(S^3)^K$ at a distance less than $\delta$ from
$\cN_{\epsilon_0/2}$ lies in $\cN_{\epsilon_0}$. Let $g\ge g(\epsilon_0/2)$
be so large that $\abs{H(x(w))-H(x(w'))}<\delta$ for all close $w,w'$. If
deleting a point $w$ from a chain leaves a rainbow sequence, then the point
$w(0)$ of colour $0$ of this sequence satisfies
$H(x(w(0)))\in\cN_{\epsilon_0/2}$ by Step~1. As $w$ is close to $w(0)$, we
get $H(x(w))\in\cN_{\epsilon_0}$, and $w$ is not blank.

\emph{Step 3.} Let $i\le2K$. The coordinate with index $i$ is a coordinate
of a component $\zeta_{(e,b)}$ of $\zeta$; let $i'$ be the index of the
other coordinate of this component. On the facets $\Gamma_i^0$ and
$\Gamma_i^1$ the component lies on the boundary of $I^2$, so that
$\omega(\zeta_{(e,b)})=n_-$ whatever the coordinate with index $i'$ is.
Hence $H(x(w))=H(x(w+\be_{i'}))$ and $\chi(w)=\chi(w+\be_{i'})$ whenever
$w$ and $w+\be_{i'}$ lie in one of these facets. Every chain of these
facets makes a step in the direction $\be_{i'}$, so it is not rainbow, and
$\Sigma_i^0=\Sigma_i^1=0$.

\emph{Step 4.} Let $2K<i\le3K$. For $w\in\Gamma_i^0$ the points $x(w)$ and
$x(w+g\be_i)$ differ only in the time $t_{i-2K}$, which is $0$ for the
first and $2L$ for the second. By \eqref{eq:closed}, $H$ takes the same
value at the two points, and $\chi(w)=\chi(w+g\be_i)$. The translation by
$g\be_i$ maps the chains of $\Gamma_i^0$ onto the chains of $\Gamma_i^1$ and
preserves step sequences and colours. Hence $\Sigma_i^0=\Sigma_i^1$.

\emph{Step 5.} The set of the values $H(\zeta,t,1)$ is compact and does not
contain $y$, so it is disjoint from $\cN_\epsilon$ for some
$\epsilon\in(0,\epsilon_0]$. For $g\ge g(\epsilon)$ no chain of the facet
$\Gamma_{d+1}^1$ is rainbow by Step~1, and $\Sigma_{d+1}^1=0$.

\emph{Step 6.} We show that
$\Sigma_{d+1}^0=(-1)^{K/2}\abs{\cZ}$ for all sufficiently large $g$, where
$\cZ$ is the set of \Cref{lem:preimages}. On the face $s=0$ of $\cB$, which
we identify with $(I^2)^B\times[0,2L]^K$, we have
$H(\zeta,t,0)=\Phi(\iota(\omega(\zeta)),t)$. Fix $\varrho>0$ such that the
closed cubes $C_z$ with centre $z$ and side $2\varrho$, $z\in\cZ$, are
pairwise disjoint, each $C_z$ lies in its corresponding set $\cA$ from
\Cref{lem:preimages} and $H(C_z,0)\subset\cN_{\epsilon_0}$ for every $z$.
Let $C'_z$ be the open cube with centre
$z$ and side $\varrho$. The values of $H(\cdot,0)$ on the complement of the
union of the cubes $C'_z$ form a compact set that does not contain $y$, so
this set is disjoint from $\cN_\epsilon$ for some
$\epsilon\in(0,\epsilon_0]$. Let $g\ge g(\epsilon)$ with $4L/g<\varrho$, and
consider a rainbow chain of $\Gamma_{d+1}^0$. By Step~1 its point $w(0)$ of
colour $0$ satisfies $H(x(w(0)))\in\cN_\epsilon$. Hence $x(w(0))\in C'_z$
for some $z\in\cZ$, and $x(w)\in C_z$ for all points $w$ of the chain.

Fix $z\in\cZ$, and let $\beta$ and $\varepsilon_l$ be as in
\Cref{lem:preimages}. Let $w\in\Gamma_{d+1}^0$ with $x(w)\in C_z$. Then $w$
is not blank, and by \eqref{eq:coordinates} each number
$\kappa_j(H(x(w)))$ is a strictly monotone function of one coordinate of
$x(w)$; let $\phi(j)$ be the index of this coordinate. Explicitly, if
$\beta(l)=\beta_0(l')$, then $\phi(2l-1)=2l'-1$ and $\phi(2l)=2l'$, and
$\phi(2K+l)=2K+l$. The function is increasing for $j\le2K$ and for
$j=2K+l$ with $\varepsilon_l=1$, and it is decreasing for $j=2K+l$ with
$\varepsilon_l=-1$. Let $\cJ_+$ be the set of the $2K+K/2$ indices $j$ of
the first kind, and $\cJ_-$ the set of the others. The map $\phi$ is a
permutation of $\{1,\dots,d\}$. It permutes the $K$ pairs $\{2l-1,2l\}$,
preserves the order within each pair and fixes the other indices. Two
pairs whose order $\phi$ reverses contribute four pairs $j<j'$ with
$\phi(j)>\phi(j')$, and there are no other such pairs, so $\phi$ is an
even permutation. The function with index $j$ takes the value $\hat y_j$
at the coordinate $z_{\phi(j)}$ of $z$, because $H(z,0)=y$. Consequently
\begin{equation}\label{eq:sides}
  \kappa_j(H(x(w)))<\hat y_j\iff
  \begin{cases}
  x(w)_{\phi(j)}<z_{\phi(j)}&\text{if }j\in\cJ_+,\\
  x(w)_{\phi(j)}>z_{\phi(j)}&\text{if }j\in\cJ_-.
  \end{cases}
\end{equation}
The coordinates of $z$ are irrational and those of the points $x(w)$ are
rational. Hence no coordinate of a point $x(w)$ equals the corresponding
coordinate of $z$, and there is exactly one point $w^\ast$ of
$\Gamma_{d+1}^0$ with $x(w^\ast)_i<z_i<x(w^\ast+\be_i)_i$ for
$1\le i\le d$.

Let $(w^0,\dots,w^d)$ be a rainbow chain of $\Gamma_{d+1}^0$ with step
sequence $\rho$ and with $x(w^r)\in C_z$ for all $r$. Let $1\le j\le d$.
The point of colour $0$ violates the left side of \eqref{eq:sides} and the
point of colour $j$ satisfies it. Along the chain the coordinate with index
$\phi(j)$ takes only its values at $w^0$ and at $w^0+\be_{\phi(j)}$, so
these two values lie on different sides of $z_{\phi(j)}$. As $\phi$ is onto
$\{1,\dots,d\}$, this gives $w^0=w^\ast$. Let $r(j)$ be the index with
$\rho(r(j))=\phi(j)$. By \eqref{eq:sides}, the left side holds for $w^r$ if
and only if $r<r(j)$ in the case $j\in\cJ_+$, and if and only if
$r\ge r(j)$ in the case $j\in\cJ_-$; the colour of $w^r$ is the least $j$
for which it holds, or $0$ if no such $j$ exists. For the point $w^r$ of colour $0$ we get $r(j)\le r$
for all $j\in\cJ_+$ and $r(j)>r$ for all $j\in\cJ_-$. Thus
$r=\abs{\cJ_+}$, the first $\abs{\cJ_+}$ steps of the chain have the
directions $\be_{\phi(j)}$ with $j\in\cJ_+$, and the other steps have the
directions $\be_{\phi(j)}$ with $j\in\cJ_-$. For $r<\abs{\cJ_+}$ the colour
of $w^r$ is the least element of the set of all $j\in\cJ_+$ with $r(j)>r$.
Each of the first $\abs{\cJ_+}$ steps removes one element from this set,
and $w^{r-1}$ and $w^r$ have the same colour unless the step with index $r$
removes the least element. Hence $r(j)$ increases with $j\in\cJ_+$. For
$r>\abs{\cJ_+}$ the colour of $w^r$ is the least element of the set of all
$j\in\cJ_-$ with $r(j)\le r$. Each of the last $\abs{\cJ_-}$ steps adds
one element to this set, and $w^{r-1}$ and $w^r$ have the same colour
unless $r=\abs{\cJ_+}+1$ or the step with index $r$ adds an element that is
less than all elements added before. Hence $r(j)$ decreases with
$j\in\cJ_-$. Let $j_1<\dots<j_\alpha$ be the elements of $\cJ_+$ and
$j'_1<\dots<j'_{\alpha'}$ those of $\cJ_-$. We have shown that
$w^0=w^\ast$, that the step sequence is
\[
  \rho=\bigl(\phi(j_1),\dots,\phi(j_\alpha),\phi(j'_{\alpha'}),\dots,\phi(j'_1)\bigr),
\]
and that the sequence of the colours is
$(j_1,\dots,j_\alpha,0,j'_{\alpha'},\dots,j'_1)$. Conversely, the chain
with these data has all its points in $C_z$, because $4L/g<\varrho$, and it
is rainbow. Since $\phi$ is even, $\sgn(\rho)$ is the sign of the sequence
$(j_1,\dots,j_\alpha,j'_{\alpha'},\dots,j'_1)$, and the sign of the sequence
of the colours is $(-1)^\alpha$ times this sign. The weight of the chain is
therefore $(-1)^\alpha=(-1)^{2K+K/2}=(-1)^{K/2}$.

As the cubes $C_z$ are pairwise disjoint, the rainbow chains of
$\Gamma_{d+1}^0$ correspond bijectively to the points of $\cZ$, and
$\Sigma_{d+1}^0=(-1)^{K/2}\abs{\cZ}$.

\emph{Conclusion.} By \Cref{lem:grid} and Steps~2 to~5,
$\Sigma_{d+1}^0=0$ for all sufficiently large $g$. By Step~6 and
\Cref{lem:preimages}, $\Sigma_{d+1}^0\ne0$ for all sufficiently large $g$.
This contradiction proves the proposition.
\end{proof}

\notepassage{8}
\Needspace{8\baselineskip}
\section{Moves that decrease the energy}\label{sec:moves}

A \emph{move} is a continuous map $\Theta:X\times[0,1]\to X$ with the
following properties: $\Theta(q,0)=q$ and $E(\Theta(q,s))\le E(q)$ for all
$q$ and $s$; the map $q\mapsto\Theta(q,1)$ is Lipschitz; and
$E(\Theta(q,1))<E(q)$ unless $\Theta(q,1)=q$. We construct two kinds of
moves. The first lemma provides a move for every vertex of $G_N$.

\begin{lemma}\label{lem:neighbour}
Let $i\in V_N$. For $q\in X$ the vector $(Aq)_i$ is nonzero. Let $T_i(q,s)$
be the labelling that agrees with $q$ outside $i$ and has at $i$ the label
\[
  \frac{(1-s)q_i+s\hat q_i}{\abs{(1-s)q_i+s\hat q_i}},\qquad \hat q_i=\frac{(Aq)_i}{\abs{(Aq)_i}}.
\]
Then $T_i$ is a move, and $T_i(q,1)=q$ if and only if $(Aq)_i$ is a
positive multiple of $q_i$. A labelling $q\in X$ is balanced if and only if
$T_i(q,1)=q$ for all $i\in V_N$.
\end{lemma}

\begin{proof}
The degree $\delta_i$ of $i$ in $G_N$ is at least $2$, because $G$ is
connected and bridgeless. By \eqref{eq:A}, $(Aq)_i\cdot q_i$ is the sum of
the $\delta_i$ numbers $\ell_{e,j}\cdot\ell_{e,j+1}$ that belong to the
edges of $G_N$ at $i$, so $(Aq)_i\cdot q_i>\delta_i/2\ge1$ by
\eqref{eq:half}. Hence $\abs{(Aq)_i}>1$ and $\hat q_i\cdot q_i>0$. The vector
$(1-s)q_i+s\hat q_i$ has the square norm
$(1-s)^2+s^2+2s(1-s)\,\hat q_i\cdot q_i\ge\frac12$, so $T_i$ is continuous,
and $q\mapsto T_i(q,1)$ is Lipschitz on $X$. Since $(Aq)_i$ does not depend
on $q_i$ and $A$ is symmetric, \eqref{eq:EA} shows that
$E(q)+q_i\cdot(Aq)_i$ does not change when the label at $i$ is changed.
Therefore
\[
  E(q)-E(T_i(q,s))=\abs{(Aq)_i}\Bigl(
  \frac{(1-s)\,\hat q_i\cdot q_i+s}{\abs{(1-s)q_i+s\hat q_i}}-\hat q_i\cdot q_i\Bigr).
\]
The denominator is at most $1$ and $(1-s)\,\hat q_i\cdot q_i+s\ge \hat q_i\cdot q_i$, so
the right side is nonnegative and $T_i(q,s)\in X$. For $s=1$ it is
$\abs{(Aq)_i}(1-\hat q_i\cdot q_i)$, which is positive unless $\hat q_i=q_i$. Thus $T_i$
is a move, and $T_i(q,1)=q$ if and only if $(Aq)_i=\abs{(Aq)_i}q_i$. If $q$
is balanced, then $t_i=(Aq)_i\cdot q_i>0$ for all $i$, which gives the last
assertion.
\end{proof}

For $R_e=\id$ the map $q\mapsto T_i(q,1)$, which replaces the label at $i$
by the normalised sum of the labels of its neighbours, is the update (2.1)
of \citep{CM03}. Jost and Todjihounde \bothcite[-0.75cm]{JT07} construct harmonic
maps from graphs to metric spaces by iterating a step of this kind with
centres of gravity of the images of the neighbours.

\bodypassage
The second lemma provides a move near a balanced labelling.

\begin{lemma}\label{lem:local}
Let $q$ be a balanced labelling in $X$, and put $\nu=\nu(q)$. There are a
subset $C$ of $X$ that contains $q$ and is open in $X$, a move $\Lambda$,
and a Lipschitz map $\psi$ from a bounded subset of $\R^\nu$ to $X$ such
that $\Lambda(q',1)$ lies in the image of $\psi$ for every $q'\in C$.
\end{lemma}

\begin{proof}
Let $\cU$ be the set of all $h\in T_q$ with $\abs{h_i}<1$ for all
$i\in V_N$. For $h\in\cU$ let $q[h]$ be the labelling with
\[
  q[h]_i=\sqrt{1-\abs{h_i}^2}\,q_i+h_i\qquad(i\in V_N).
\]
The map $h\mapsto q[h]$ is a bijection from $\cU$ onto the set $M_q$ of all
$q'\in M$ with $q'_i\cdot q_i>0$ for all $i$, which is open in $M$. Its
inverse maps $q'$ to the family of the vectors $q'_i-(q'_i\cdot q_i)q_i$
and is the restriction of a linear map. Both maps are continuous, and
$h\mapsto q[h]$ is Lipschitz on every set of the form $\abs{h}\le c$ with
$c<1$.

Let $f(h)=E(q[h])$ for $h\in\cU$. This function is smooth. For $h\in\cU$
and $w\in T_q$ we write $f''(h)[w]$ for the second derivative of
$\tau\mapsto f(h+\tau w)$ at $\tau=0$; it is a quadratic form in $w$ that
depends continuously on $h$. By \Cref{lem:identity},
$f(h)=E(q)+\frac12Q_q(q[h]-q)$, and
$\abs{q[h]-q-h}\le\abs{h}^2$ because $1-\sqrt{1-x}\le x$ for
$0\le x\le1$. Hence $f(h)-E(q)-\frac12Q_q(h)$ is bounded by a constant
times $\abs{h}^3$ near $0$, and therefore
\[
  f''(0)[w]=Q_q(w)\qquad(w\in T_q).
\]
Let $T_q^-$, $T_q^+$ and $\mu$ be as in \eqref{eq:split}, and let $c_1$ be
a number with $\abs{Q_q(w)}\le c_1\abs{w}^2$ for all $w\in T_q$. By the
continuity of $f''$ there is $\varrho\in(0,\frac12)$ such that
$\abs{f''(h)[w]-Q_q(w)}\le\frac\mu2\abs{w}^2$ for all $w\in T_q$ and all
$h$ in the set
\[
  \cK=\{x+z:\ x\in T_q^-,\ z\in T_q^+,\ \abs{x}\le\varrho,\ \abs{z}\le\varrho\}.
\]
The set $\cK$ is convex and compact. Its points satisfy
$\abs{x+z}^2=\abs{x}^2+\abs{z}^2\le2\varrho^2<\frac12$, so $\cK$ lies in
$\cU$, and $h\mapsto q[h]$ is Lipschitz on $\cK$. With
$c_2=c_1+\frac\mu2$, \eqref{eq:split} gives
\begin{equation}\label{eq:second}
  \tfrac\mu2\abs{z}^2-c_2\abs{x}^2\le f''(h)[x+z]\le c_2\abs{x+z}^2
  \qquad(h\in\cK,\ x\in T_q^-,\ z\in T_q^+).
\end{equation}

For $h,h'\in\cK$ put
$\Delta(h,h')=\frac12f(h)+\frac12f(h')-f(\frac12(h+h'))$. Let
$h_0=\frac12(h+h')$ and $w=\frac12(h-h')$, and let
$\phi(\tau)=f(h_0+\tau w)$ for $-1\le\tau\le1$. Then
$\phi''(\tau)=f''(h_0+\tau w)[w]$, and Taylor's formula gives
\[
  \Delta(h,h')=\tfrac12\bigl(\phi(1)+\phi(-1)-2\phi(0)\bigr)
  =\tfrac12\int_0^1(1-\tau)\bigl(\phi''(\tau)+\phi''(-\tau)\bigr)\,d\tau.
\]
By \eqref{eq:second}, for $h=x+z$ and $h'=x'+z'$ with $x,x'\in T_q^-$ and
$z,z'\in T_q^+$,
\begin{equation}\label{eq:midpoint}
  \tfrac{\mu}{16}\abs{z-z'}^2-\tfrac{c_2}{8}\abs{x-x'}^2
  \le\Delta(h,h')\le\tfrac{c_2}{8}\abs{h-h'}^2.
\end{equation}

Let $x\in T_q^-$ with $\abs{x}\le\varrho$. The continuous function
$z\mapsto f(x+z)$ on the ball of all $z\in T_q^+$ with $\abs{z}\le\varrho$
has a minimum. By \eqref{eq:midpoint} with $x'=x$, its value at the
midpoint of two distinct points is less than the mean of its values at the
two points, so the minimum is attained at exactly one point, which we call
$z^\ast(x)$. By \eqref{eq:second} the function
$\tau\mapsto f(x+(1-\tau)z+\tau z^\ast(x))$ has a nonnegative second derivative
on $[0,1]$, so it is convex, and
\begin{equation}\label{eq:convex}
\begin{aligned}
  f\bigl(x+(1-\tau)z+\tau z^\ast(x)\bigr)&\le(1-\tau)f(x+z)+\tau f(x+z^\ast(x))\\
  &\le f(x+z)\qquad(0\le\tau\le1).
\end{aligned}
\end{equation}
The second inequality is strict if $\tau>0$ and $z\ne z^\ast(x)$, because
$z^\ast(x)$ is the only point at which the minimum is attained. The map $z^\ast$ is
Lipschitz. Indeed, let $x,x'\in T_q^-$ with $\abs{x},\abs{x'}\le\varrho$,
and put $z=z^\ast(x)$, $z'=z^\ast(x')$ and $z''=z^\ast(\frac12(x+x'))$. The minimising
properties of the three points give $f(x+z)\le f(x+z'')$,
$f(x'+z')\le f(x'+z'')$ and
$f(\frac12(x+x')+\frac12(z+z'))\ge f(\frac12(x+x')+z'')$. Hence
$\Delta(x+z,x'+z')\le\Delta(x+z'',x'+z'')$, and \eqref{eq:midpoint} yields
\begin{gather*}
  \tfrac{\mu}{16}\abs{z-z'}^2-\tfrac{c_2}{8}\abs{x-x'}^2\le\tfrac{c_2}{8}\abs{x-x'}^2,\\
  \text{that is,}\qquad
  \abs{z^\ast(x)-z^\ast(x')}^2\le\tfrac{4c_2}{\mu}\abs{x-x'}^2.
\end{gather*}

Let $\eta:\cK\to[0,1]$ be the Lipschitz function
\[
  \eta(x+z)=\min\bigl\{1,\max\{0,\,2-3\max(\abs{x},\abs{z})/\varrho\}\bigr\}.
\]
It is $1$ if $\abs{x},\abs{z}\le\varrho/3$, and it is $0$ if
$\max(\abs{x},\abs{z})\ge2\varrho/3$. For $q'\in M$ and $s\in[0,1]$ we put
\begin{multline*}
  \Lambda_0(q',s)=q\bigl[x+z+s\,\eta(x+z)\,(z^\ast(x)-z)\bigr]\\
  \text{if }q'=q[x+z]\text{ with }x+z\in\cK,
\end{multline*}
and $\Lambda_0(q',s)=q'$ if $q'$ is not of this form. This is a continuous
map from $M\times[0,1]$ to $M$. Indeed, the first formula defines a
continuous map on the product of the compact set $q[\cK]$ with $[0,1]$, and
it gives $q'$ on the set where $\eta=0$. The points $q[h]$ with
$h\in\cK$ and $\eta(h)>0$ form an open subset $M'$ of $M$, because the
points $h$ with $\max(\abs{x},\abs{z})<2\varrho/3$ form an open subset of
$\cU$. So $M$ is the union of the closed sets $q[\cK]$ and
$M\setminus M'$, and $\Lambda_0(q',s)=q'$ on the second set. The map
$q'\mapsto\Lambda_0(q',1)$ is Lipschitz on $q[\cK]$, since it is composed of
the linear map $q'\mapsto h$, a Lipschitz map of $\cK$ to itself, and the
map $h\mapsto q[h]$. It is the identity outside the compact set $M''$ of the
points $q[h]$ with $\max(\abs{x},\abs{z})\le2\varrho/3$, and $M''$ has a
positive distance from the closed set $M\setminus q[\cK^\circ]$, where
$\cK^\circ$ is the set of the $x+z$ with $\abs{x},\abs{z}<\varrho$. Two
points of $M$ both lie in $q[\cK]$, or both lie outside $M''$, or their
distance is at least the distance of these two sets. As $M$ is bounded,
$q'\mapsto\Lambda_0(q',1)$ is Lipschitz on $M$.

By \eqref{eq:convex} with $\tau=s\,\eta(x+z)$ we have
$E(\Lambda_0(q',s))\le E(q')$ for all $q'$ and $s$, and
$E(\Lambda_0(q',1))<E(q')$ unless $\Lambda_0(q',1)=q'$. Consequently
$\Lambda_0$ maps $X\times[0,1]$ to $X$, and its restriction $\Lambda$ to
$X\times[0,1]$ is a move. Let $C$ be the set of all points $q[x+z]$ in $X$
with $\abs{x},\abs{z}<\varrho/3$. It contains $q$, it is open in $X$, and
$\Lambda(q[x+z],1)=q[x+z^\ast(x)]$ for $q[x+z]\in C$. Finally let $\Omega$ be the
set of all $x\in T_q^-$ with $\abs{x}\le\varrho$ and $q[x+z^\ast(x)]\in X$, and
let $\psi(x)=q[x+z^\ast(x)]$ for $x\in\Omega$. An orthonormal basis identifies
$T_q^-$ with $\R^\nu$. The set $\Omega$ is bounded, the map $\psi$ is
Lipschitz, and $\Lambda(q',1)\in\psi(\Omega)$ for all $q'\in C$.
\end{proof}

\Needspace{6\baselineskip}
The next proposition combines the two kinds of moves.

\begin{proposition}\label{prop:collapse}
Suppose that $\nu(q)<2K$ for every balanced labelling $q\in X$. Then there
are a continuous map $D:X\times[0,1]\to X$ with $D(q,0)=q$ for all
$q\in X$ and finitely many Lipschitz maps $\psi_j:\Omega_j\to X$, where
$\Omega_j$ is a bounded subset of $\R^{d_j}$ with $d_j<2K$, such that every
point $D(q,1)$, $q\in X$, lies in the image of one of the maps $\psi_j$.
\end{proposition}

\begin{proof}
By \Cref{lem:neighbour}, the set $X_0$ of the balanced labellings in $X$
is the set of the common fixed points of the continuous maps
$q\mapsto T_i(q,1)$, $i\in V_N$. It is closed in $X$, hence compact. For
every $q\in X_0$, \Cref{lem:local} provides a set $C$, a move
$\Lambda$ and a map $\psi$. Finitely many of the sets $C$ cover $X_0$; let
$C_j$, $\Lambda_j$ and $\psi_j:\Omega_j\to X$, $1\le j\le Y$, be these
sets with their moves and maps. Here $\Omega_j$ is a bounded subset of
$\R^{d_j}$ with $d_j<2K$ by hypothesis. Let $\Theta_1,\dots,\Theta_{Y'}$ be
the list of moves that consists of the moves $T_i$ of
\Cref{lem:neighbour}, $i\in V_N$, in some order, followed by
$\Lambda_1,\dots,\Lambda_Y$; thus $Y'=\abs{V_N}+Y$. Let $F_0$ be the
identity of $X$, and let $F_j(q)=\Theta_j(F_{j-1}(q),1)$ for
$1\le j\le Y'$. The maps $F_j$ are Lipschitz, and
$E(F_j(q))\le E(F_{j-1}(q))$. Put $F=F_{Y'}$.

Let $\cV$ be the set of all $q\in X$ such that
$F_{\abs{V_N}+j-1}(q)\in C_j$ for some $j\in\{1,\dots,Y\}$. It is open in
$X$. We claim that $E(F(q))<E(q)$ for all $q\in X\setminus\cV$. Suppose
that $E(F(q))=E(q)$. Then $E(F_j(q))=E(F_{j-1}(q))$ for all $j$, so
$F_j(q)=F_{j-1}(q)$ by the last property of a move, and $F_j(q)=q$ for all
$j$. In particular $T_i(q,1)=q$ for all $i\in V_N$, and $q$ is balanced by
\Cref{lem:neighbour}. Hence $q\in C_j$ for some $j$, and
$F_{\abs{V_N}+j-1}(q)=q\in C_j$ shows that $q\in\cV$. This proves the
claim.

The function $E-E\circ F$ is continuous and positive on the compact set
$X\setminus\cV$. Let $\delta>0$ be a lower bound for it on this set, and
let $r_0$ be an integer with $r_0\delta>E_0$. Let $q\in X$. If none of the
points $F^r(q)$, $0\le r<r_0$, were in $\cV$, we would get
$E(F^{r_0}(q))\le E_0-r_0\delta<0$. Hence there are $r<r_0$ and $j$ with
$F_{\abs{V_N}+j-1}(F^r(q))\in C_j$. The next map of the list takes this
point to a point of $\psi_j(\Omega_j)$, so that
\[
  F^{r_0}(q)\in\Xi_{r,j}\bigl(\psi_j(\Omega_j)\bigr),\qquad
  \Xi_{r,j}=F^{r_0-r-1}\circ\Theta_{Y'}(\cdot,1)\circ\dots\circ\Theta_{\abs{V_N}+j+1}(\cdot,1).
\]
The maps $\Xi_{r,j}\circ\psi_j:\Omega_j\to X$ with $0\le r<r_0$ and
$1\le j\le Y$ are Lipschitz, and every point $F^{r_0}(q)$ lies in the image
of one of them.

It remains to define $D$. Let $\Theta'_1,\dots,\Theta'_{r_0Y'}$ be the list
of moves that repeats the list $\Theta_1,\dots,\Theta_{Y'}$ $r_0$ times. Let
$D^{(0)}$ be the identity of $X$ and
$D^{(j)}(q)=\Theta'_j(D^{(j-1)}(q),1)$, so that $D^{(r_0Y')}=F^{r_0}$. For
$1\le j\le r_0Y'$ and $0\le\tau\le1$ we put
\[
  D\bigl(q,(j-1+\tau)/(r_0Y')\bigr)=\Theta'_j(D^{(j-1)}(q),\tau).
\]
The two definitions at $s=j/(r_0Y')$ agree and give $D^{(j)}(q)$, so $D$ is
continuous. Moreover $D(q,0)=q$ and $D(q,1)=F^{r_0}(q)$.
\end{proof}

\notepassage{8}
\Needspace{8\baselineskip}
\section{A balanced labelling with many nonpositive eigenvalues}\label{sec:proof}

The following lemma shows that Lipschitz images of sets of dimension less
than $3K$ do not cover $(S^3)^K$.

\begin{lemma}\label{lem:cover}
Let $\psi_j:\Omega_j\to(\R^4)^K$, $1\le j\le Y$, be Lipschitz maps, where
$\Omega_j$ is a bounded subset of $\R^{d_j}$ with $d_j<3K$. Then the union
of the sets $\psi_j(\Omega_j)$ does not contain $(S^3)^K$.
\end{lemma}

\begin{proof}
Let $c_0\ge1$ be a Lipschitz constant for all $\psi_j$ and $\varrho\ge1$ a
number such that every $\Omega_j$ lies in a cube of side $\varrho$. Let
$0<\delta\le1$. A cube of side $\varrho$ in $\R^{d_j}$ is covered by at
most $(2\varrho/\delta)^{d_j}$ cubes of side $\delta$, because
$\varrho/\delta\ge1$, and each of these has the diameter
$\delta\sqrt{d_j}\le2K\delta$. Hence the union of the sets
$\psi_j(\Omega_j)$ is covered by at most $Y(2\varrho/\delta)^{3K-1}$ sets of
diameter at most $2c_0K\delta$.

For $x=(x_1,\dots,x_K)\in(\R^3)^K$ with all coordinates in
$[-\frac14,\frac14]$ let $p(x)$ be the point of $(S^3)^K$ with the
components $(\sqrt{1-\abs{x_l}^2},x_l)$. Then
$\abs{p(x)-p(x')}\ge\abs{x-x'}$. Consider the points $x$ all of whose
coordinates are integer multiples of $4c_0K\delta$. The interval
$[-\frac14,\frac14]$ contains at least $1/(16c_0K\delta)$ of these multiples, so there are at least
$(16c_0K\delta)^{-3K}$ such points, and the distance of two distinct points
$p(x)$ of this kind is at least $4c_0K\delta$, so a set of diameter at most
$2c_0K\delta$ contains at most one of them. If the union of the sets
$\psi_j(\Omega_j)$ contained $(S^3)^K$, we would get
\[
  (16c_0K\delta)^{-3K}\le Y(2\varrho/\delta)^{3K-1},\quad\text{that is,}\quad
  \delta^{-1}\le Y(2\varrho)^{3K-1}(16c_0K)^{3K},
\]
for all $\delta\in(0,1]$, which is false.
\end{proof}

\newpage
We can now produce the balanced labelling required in
\Cref{prop:lengths}.

\begin{proposition}\label{prop:critical}
There is a balanced labelling $q$ with $E(q)\le E_0$ and $\nu(q)\ge2K$.
\end{proposition}

\begin{proof}
Suppose that $\nu(q)<2K$ for every balanced labelling $q\in X$. Let $D$ and
$\psi_j:\Omega_j\to X$, $1\le j\le Y$, be as in \Cref{prop:collapse}. By
\Cref{prop:onto}, every point of $(S^3)^K$ is of the form
$\Phi(D(\iota(u),1),t)$ with $u\in P$ and $t\in[0,2L]^K$, and
$D(\iota(u),1)=\psi_j(x)$ for some $j$ and some $x\in\Omega_j$. Hence
$(S^3)^K$ is the union of the images of the maps
\[
  \Omega_j\times[0,2L]^K\to(\R^4)^K,\qquad(x,t)\mapsto\Phi(\psi_j(x),t),
\]
which are Lipschitz by \Cref{lem:lip} and are defined on bounded subsets of
$\R^{d_j+K}$ with $d_j+K<3K$. This contradicts \Cref{lem:cover}.
\end{proof}

\Needspace{6\baselineskip}
In \Cref{prop:critical} the number $2K$ is the dimension of the family
$\iota(P)$. By a proposition of Viterbo \bothcite{Vi88}, a minimax of a $C^2$ function on a closed finite-dimensional manifold over a nonzero homology class of dimension $d$ yields a critical point whose index $i$ and nullity $n$ satisfy $i\le d\le i+n$, provided that the critical points at the minimax value are isolated.

\begin{proof}[Proof of \Cref{thm:main,thm:rot}]
\Cref{thm:main} is the case of \Cref{thm:rot} in which every $R_e$ is the
identity. By the remarks after \Cref{thm:rot}, and since a component
without edges imposes no condition, it suffices to prove \Cref{thm:rot} for
a connected bridgeless graph $G$ with $n$ vertices and $m\ge1$ edges that
is oriented as in \Cref{lem:walk}. For every even integer $k\ge2$,
\Cref{prop:critical,prop:lengths} give a map $x_k:E\to\R^3$ that satisfies
\eqref{eq:rotated} at every vertex and
\[
  \sum_{e\in E}\bigl(\abs{x_k(e)}-1\bigr)^2<\frac{3n+1}{k}.
\]
The maps $x_k$ are bounded, so a subsequence converges to a map
$x:E\to\R^3$. The equations \eqref{eq:rotated} are linear and hold for $x$,
and $\abs{x(e)}=1$ for every $e\in E$ because $(3n+1)/k$ tends to zero.
\end{proof}

\bodypassage
\Needspace{10\baselineskip}
\begingroup
\fontsize{11}{13.5}\selectfont
\setlength{\bibsep}{0pt}

\endgroup
\end{document}